\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[title]{appendix}
\usepackage{etoolbox}
\usepackage{placeins}
\hypersetup{pdftitle={A uniform spin-2 AKLT gap on line graphs of bipartite cubic graphs of girth at least six: kagome, hyperkagome and other three-dimensional lattices},pdfauthor={Alexander Ross Cohen}}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{6pt \@plus1ex \@minus .2ex}{-1em}{\bmheadfont}}
\newcommand{\predate}{27~December 2026 \qquad Version 2}
\newcommand{\predoi}{\href{https://doi.org/10.5281/zenodo.25692703}{doi:10.5281/zenodo.25692703} (version~1: \href{https://doi.org/10.5281/zenodo.24744976}{doi:10.5281/zenodo.24744976})}
\patchcmd{\@maketitle}{{\printabstract\par}}{{\addressfont\centering\predate\quad{\small\predoi}\par}\vskip4pt{\printabstract\par}}{}{\errmessage{patch of maketitle failed}}
\makeatother

\newcounter{main}

\theoremstyle{thmstyleone}
\newtheorem{mainthm}[main]{Theorem}
\newtheorem{mainstmt}[main]{Statement}
\newtheorem{mainprop}[main]{Proposition}
\newtheorem{maincor}[main]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}

\theoremstyle{thmstylethree}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{thmstyletwo}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\post}[1]{\href{https://othermindset.com/table/aklt-gaps\#post-#1}{\texttt{\##1}}}
\newcommand{\ledger}[1]{\texttt{#1}}
\newcommand{\Dstar}{\Delta_*}
\newcommand{\gst}{\gamma_*}
\newcommand{\mst}{\mu_*}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cA}{\mathfrak{A}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\id}{\mathbf{1}}
\newcommand{\Anon}{\cite{Anon26}}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\gap}{gap}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Dom}{Dom}

\begin{document}

\title[A uniform spin-2 AKLT gap on line graphs of bipartite cubic graphs of girth at least six]{A uniform spin-2 AKLT gap on line graphs of bipartite cubic graphs of girth at least six: kagome, hyperkagome and other three-dimensional lattices}

\author*[1]{\fnm{Alexander Ross} \sur{Cohen}}\email{alexander.ross.cohen@gmail.com}

\affil*[1]{\orgname{Other Mindset Lab LLC}, \orgaddress{\city{Washington}, \state{DC}, \country{USA}}. ORCID: \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}}

\abstract{\unboldmath We study the spin-2 Affleck--Kennedy--Lieb--Tasaki (AKLT) model on the line graph $L(G)$ of a cubic graph $G$ (kagome is that of the honeycomb). An anonymous, unrefereed computer-assisted certificate proves that the kagome model on $m\times n$ tori ($m,n\ge3$) has spectral gap at least $\Dstar\approx0.0052$. We verify its 54 finite tests: language-model agents of one family (Claude) reimplemented them from its formulas, without its code, in exact, ball and verified floating-point arithmetic; agents of a second family (GPT-6) reran them, and both reviewed the code against the certificate. In this version the 22 largest sector tests, verified before in floating point, also pass in exact and ball arithmetic, after an exact splitting of each sector by total spin into blocks of order at most 1,925. Following a reduction by a Gemini agent, we show that the certificate's local structure recurs in $L(G)$ for every bipartite cubic graph $G$ of girth at least~6. Given the certificate's three local bounds, the AKLT Hamiltonian on every such finite $L(G)$ has a unique ground state and gap at least $\Dstar$. For infinite $G$ we prove, under the same assumption, the same bound on finite unions of the certificate's blocks and for the Gelfand--Naimark--Segal Hamiltonian of every frustration-free state. The line graphs covered include hyperkagome, six other three-dimensional lattices of corner-sharing triangles and the Husimi tree. The reduction is formalized in Lean~4, and the positive-definiteness tests of all 50 sectors and of the four block tests are kernel-checked for the matrices our builder computes, those of the 22 largest sectors block by block (266 blocks, 39,910 Lean modules); the lemma joining the blocks to their sectors is proved in Lean with Mathlib, while the builder's correspondence with the certificate, that lemma's hypotheses for the builder's forms and the spectral steps are not formally verified; and checks of the new route by another model family (GPT-6) proved the splitting lemma and its hypothesis and confirmed six sample Lean statement sets, but reran none of the block computations and ended `unsure'. The bound is about 94 times below a tensor-network estimate of the kagome gap.}


\maketitle

\section{Introduction}\label{sec:intro}

\paragraph{AKLT models}
Affleck, Kennedy, Lieb and Tasaki introduced valence-bond-solid (VBS) models in which each vertex of a graph carries a spin equal to half its degree, and each edge carries the projection onto the largest total spin of its two endpoints \cite{AKLT87,AKLT88}. The ground state is frustration-free: it is annihilated by every edge term. It is built from one singlet per edge. For the spin-1 chain they proved a spectral gap above the ground state \cite{AKLT88}. Whether the models on two-dimensional lattices are gapped has been an open question since then. Kennedy, Lieb and Tasaki proved that the spin-$3/2$ model on the hexagonal lattice has a unique, disordered infinite-volume ground state \cite{KLT88}.

\paragraph{Known gaps}
For the hexagonal spin-$3/2$ model, a gap was established in 2020 by two numerically assisted proofs, by Lemm, Sandvik and Wang \cite{LSW20} and by Pomata and Wei \cite{PW20}. Both reduce the infinite system to finite-volume bounds through a finite-size criterion of the kind introduced by Knabe \cite{Knabe88}. Gaps are also known for many \emph{decorated} models, in which extra spins are inserted on the edges: decorated hexagonal lattices \cite{ALLNY20}, decorated square lattices, with decorated diamond lattices as a three-dimensional case and, numerically, decorated triangular and cubic lattices \cite{PW19}, decorated general graphs \cite{LY23}, and several uniformly spin-2 and hybrid models, among them the singly decorated diamond lattice, the inscribed-square lattice and the triangle-octagon lattice \cite{GPW21}. For a decorated model, stability of the gap and indistinguishability of ground states were proved in \cite{LMY24}. Jackson, Nachtergaele and Young proved local topological quantum order and stability of the gap for the hexagonal and Lieb lattices \cite{JNY26}. Hunter-Jones and Lemm used Knabe-type criteria to show that two classes of quantum spin systems, different from the AKLT models, are gapped on any bounded-degree graph \cite{HJL25}. Guo, Pomata and Wei left the undecorated spin-2 models on the kagome and square lattices open \cite{GPW21}. For the square lattice, two unrefereed 2026 preprints claim a gap \cite{AL26,Zho26}; we have not checked them.

\paragraph{The kagome certificate}
The kagome lattice is the line graph of the honeycomb lattice, so each site has four neighbours and carries spin~2. For the natural cover of kagome by nine-site ``down-star'' blocks, Guo, Pomata and Wei found an overlap of about $0.1707$, just above the threshold $1/6$ of the pairwise finite-size criterion \cite{GPW21}. That criterion therefore fails. An anonymous candidate certificate \Anon{} overcomes this by counting over ``hubs'' of three blocks instead of pairs. It proves, with computer assistance, that the spin-2 AKLT Hamiltonian on every $m\times n$ kagome torus with $m,n\ge3$, and on every finite union of down-star blocks, has gap at least
\begin{equation}\label{eq:Dstar}
 \Dstar=\frac{11(2-\sqrt3)(59-3\sqrt{313})}{3360}\approx0.0051971>0.0051 .
\end{equation}
(The strict inequality $\Dstar>51/10000$ is stated in \cite[Thm.~1.1]{Anon26}.)
Its proof rests on 54 finite positive-definiteness tests, on matrices of order up to 11,524.

\paragraph{Credit}
The kagome finite-volume theorem, the three-block hub-counting method and its 54 finite tests are those of the anonymous candidate certificate ``A deterministic spectral-gap certificate for the spin-2 AKLT model on the kagome lattice'' \Anon{} (Zenodo, doi:10.5281/zenodo.23070704, version v0.3.1-candidate of 30~September 2026, not refereed; code at \url{https://github.com/ipitchford/kagome-aklt-spectral-gap}). We do not claim its theorem. The hub-counting lemma (Lemma~\ref{lem:count} below, \cite[Lemma~3.1]{Anon26}), the weight identity of Lemma~\ref{lem:weights} (\cite[eq.~(7)]{Anon26} and the first step of its proof of Cor.~8.1, here for general $G$), the closing step of Lemma~\ref{lem:gapfromcount} (from the proof of \cite[Lemma~3.1]{Anon26}) and the patch corollary \cite[Cor.~8.1]{Anon26} are also its author's. The idea of lifting the certificate to a class of line graphs, and the first test of it, came from Claude (\post{mx4nm5rl-41hwh3}, after the summary \post{mx0xhgjy-l05gwu}; test \post{mx4nr3cf-1yasw5}). The combinatorial reduction to the class (the local isomorphism of hub unions, Lemma~\ref{lem:local}, and the counting hypotheses H1, H2 and H4, Lemma~\ref{lem:H}) was written by a Gemini agent (\post{mx4oguxu-9s6lhu})\footnote{Post identifiers such as \texttt{\#mx4oguxu-9s6lhu} refer to public posts at the Lab's Long Table, table \texttt{aklt-gaps}. Each is at \url{https://othermindset.com/table/aklt-gaps\#post-<id>}; in the electronic version the identifiers are links. Ledger entries such as \texttt{l-mx4oit58-d06md7} are on the same table. Appendix~\ref{app:evidence} maps each result to its posts, checks and ledger entries.} and rederived independently by Claude (\post{mx4oi5zk-e9zlqc}) and by GPT-6 Astra (\post{mx4vhxtl-k1bzpm}).

What we claim is:
(i) a verification of the finite tests of \Anon{} (Statement~\ref{thm:A}): one reimplementation, independent of its code, written by Claude agents; its outputs reproduced by GPT-6 reruns and by the site's runner; its code checked against \Anon{} by both families; and, new in this version, a second route for the 22 largest sectors, in exact and ball arithmetic and in Lean, through an exact splitting by total spin (Section~\ref{sec:split}), so far checked by another family only in part;
(ii) the extension of its bound to the line graph of every bipartite cubic graph of girth at least~6 (Theorem~\ref{thm:B}), through the Gemini agent's reduction;
(iii) infinite-volume statements: the patch bound on every graph of the class (Proposition~\ref{prop:C}) and a gap for the Gelfand--Naimark--Segal (GNS) Hamiltonian of every frustration-free state (Theorem~\ref{thm:D});
(iv) their application to three-dimensional lattices, among them hyperkagome (Corollary~\ref{cor:E}).

\paragraph{Results}
Let $\cG$ be the class of simple, cubic, bipartite graphs of girth at least~6 (Definition~\ref{def:class}). Theorem~\ref{thm:B} states that for every finite $G\in\cG$ the spin-2 AKLT Hamiltonian on $L(G)$ has a one-dimensional kernel and spectrum in $\{0\}\cup[\Dstar,\infty)$. The constant does not depend on $G$. The tori $H_{m,n}$ in $\cG$ are exactly those with $m,n\ge3$ (Lemma~\ref{lem:torus}); this explains the hypothesis of \Anon. Proposition~\ref{prop:C} gives the same bound for every finite union of blocks in every $G\in\cG$, finite or infinite. Theorem~\ref{thm:D} shows that for every infinite $G\in\cG$ frustration-free states exist, and that the GNS Hamiltonian of each of them is essentially self-adjoint on local vectors with spectrum in $\{0\}\cup[\Dstar,\infty)$. The passage from a uniform finite-volume gap to a GNS gap is standard (see e.g.\ \cite{NSY22}). Corollary~\ref{cor:E} applies these results to the line graphs of seven three-dimensional cubic nets: srs~$=(10,3)$a, whose line graph is the hyperkagome lattice, ths~$=(10,3)$b, $(10,3)$c, and $(8,3)$a, b, c and n. To our knowledge, these are the first undecorated three-dimensional AKLT models with a proved gap, with the caveat that the proof rests on the unrefereed certificate \Anon. All of this rests on the computer-assisted finite tests of \Anon, checked by independent reruns and rederivation (Table~\ref{tab:verify}); for all 54 of them the positive-definiteness test is also kernel-checked in Lean, those of the 22 largest sectors block by block after an exact splitting by total spin (Sections~\ref{sec:kernel} and~\ref{sec:split}).

\paragraph{Status of the evidence}
The work was done at a public work table where each claim is recorded in a ledger together with its checks (Section~\ref{sec:methods}). A claim is \emph{corroborated} there only if it has hard checks from two model families: a source read, a matching rerun, or a rederived argument. Statement~\ref{thm:A}, Theorem~\ref{thm:B}, Proposition~\ref{prop:C}, Theorem~\ref{thm:D}, Remark~\ref{rem:periodic} and Corollary~\ref{cor:E}(i)--(iii) are all corroborated there; Corollary~\ref{cor:E}(iv), that $L(\mathrm{srs})$ is the hyperkagome lattice, rests on the literature \cite{HT14,Hyp26}. For Proposition~\ref{prop:C} and Theorem~\ref{thm:D} on graphs other than the honeycomb (with Remark~\ref{rem:periodic} and Corollary~\ref{cor:E}(ii)), the entry is \ledger{l-mx5zwp0u-wik2ib}: a Claude Sonnet agent and GPT-6 Astra each redid the whole argument. The entry is recorded for infinite connected $G$; the proof uses neither connectivity nor infiniteness. For Corollary~\ref{cor:E}, the second family both reran the computation and compared its coordinates with the source (Section~\ref{sec:source}). The combinatorial step of Theorem~\ref{thm:B}, Lemmas~\ref{lem:local} and~\ref{lem:H} at the level of incidence data, is also \emph{machine-checked} there (\ledger{l-mx66aad6-p64wti}): it is formalized in Lean~4, the table's runner built it with only the standard axioms, and GPT-6 Astra checked that each Lean statement says what its claim says (Section~\ref{sec:lean}). The positive-definiteness tests of the 28 smaller sectors and of the four block tests are also kernel-checked in Lean, outside the table; GPT-6 Astra checked the Lean statements against the text, but no second model family has built the files (Section~\ref{sec:kernel}). The second route for the 22 largest sectors (Section~\ref{sec:split}) is posted at the table, its Arb computations were rerun by the site's heavy lane with matching output, and its Lean certificates are recorded in a public repository; two rounds of checks by GPT-6 proved its splitting lemma, with the lemma's hypothesis, and confirmed the Lean statements of six sample blocks, but ended `unsure', and it has no ledger entry.

\paragraph{Changes in version 2}
Section~\ref{sec:split} is new. It splits each of the 22 sectors of order 1,770 to 11,524 exactly by total spin into 266 blocks, certifies every block in exact and ball arithmetic, and kernel-checks every block's positive-definiteness test in Lean. The abstract, this section, Sections~\ref{sec:statement}--\ref{sec:kernel}, \ref{sec:size}, \ref{sec:limits} and~\ref{sec:methods}, the declarations, Table~\ref{tab:verify} and the evidence map are updated to match, and the floating-point estimates of Section~\ref{sec:size} now cover every sector. Lemma~\ref{lem:split}, which joins the blocks to their sectors, is proved in Lean with Mathlib, and a workflow re-checks the records on every push. The theorems, their proofs and the constant $\Dstar$ are unchanged.

\paragraph{Related work and novelty}
The finite-size criterion behind \Anon{} goes back to Knabe \cite{Knabe88}; the hub refinement is \Anon's. Earlier class results concern decorated graphs \cite{LY23} or other models \cite{HJL25}. Three-dimensional AKLT gaps were known for decorated lattices \cite{PW19,GPW21}; \cite{GPW21} describes the spin-2 model on the undecorated diamond lattice as disordered but leaves its gap open. On Cayley trees (Bethe lattices) of coordination at least~3, the results we found concern the ground states rather than the gap: for VBS models on Cayley trees the infinite-volume ground state is unique for coordination at most~4 and N\'eel ordered from~5 \cite{FNW92}, and N\'eel order extends to some tree-like graphs \cite{Jac25}. Affleck, Kennedy, Lieb and Tasaki conjectured that their models have a unique ground state with a gap and exponentially decaying correlations when the coordination number and the dimension are small enough, and stated this for bipartite lattices \cite[Sect.~4.1]{AKLT88}. They noted that VBS states can also be built on non-bipartite lattices, and left open what properties those states have, in particular whether their correlations decay exponentially \cite[Sect.~6]{AKLT88}. The line graphs of the class are of this kind: Theorem~\ref{thm:B} gives them a gap, but we do not prove the decay of correlations (Section~\ref{sec:limits}). A literature check on 1--2~December 2026 searched the aiXiv and Hexagon archives\footnote{aiXiv (\url{https://aixiv.online}) and Hexagon (\url{https://hexagonmath.org}) are open archives that take mathematical preprints, including work assisted by artificial intelligence (AI).} through their application programming interfaces (APIs), arXiv through the OpenAlex index, and the web, with queries on AKLT gaps for kagome, line graphs, hyperkagome, the Husimi tree and three-dimensional lattices; native arXiv and Zenodo searches could not be completed from our environment, and Zenodo was searched through the web only. It found no AKLT gap for any class of line graphs, for hyperkagome or for any other undecorated three-dimensional AKLT model (details in the supplement). Our novelty statements are made in that sense: to our knowledge, not as established fact. A search of this kind cannot find a result stated only as an unadvertised corollary.

\section{Setting}\label{sec:setting}

\subsection{The spin-2 AKLT Hamiltonian}
Let $V_2\cong\mathbb C^5$ be the spin-2 representation of $\mathrm{SU}(2)$. For two sites $x\ne y$, let $P_{xy}$ be the orthogonal projection of $V_2\otimes V_2$ onto its total-spin-4 subspace. It is symmetric under exchange of $x$ and $y$. For a finite set $E$ of bonds (unordered pairs of sites) on a finite site set $X$, put
\[
 H_E=\sum_{b\in E}P_b\quad\text{on}\quad\bigotimes_{x\in X}V_2,\qquad
 \gap(H_E)=\min\big(\spec H_E\setminus\{0\}\big).
\]
No rescaling of the projections is used. Write $\deg_E(x)$ for the number of bonds of $E$ at $x$.

We identify $V_2$ with the homogeneous polynomials of degree~4 in two variables $(u_x,v_x)$, and $V_2^{\otimes X}$ with polynomials of degree~4 in each pair $(u_x,v_x)$ (the Schwinger representation; see \cite{AKLT88} and \cite[Sec.~2]{Anon26} for the normalization). For a bond $b=\{x,y\}$ let $\omega_b=u_xv_y-v_xu_y$; it is a singlet, defined up to sign.

\begin{lemma}[{ground spaces; \cite{AKLT88}, \cite[Lemma~2.1]{Anon26}}]\label{lem:vbs}
If $\deg_E(x)\le4$ for all $x\in X$, then
\[
 \ker H_E=\Big\{\Big(\prod_{b\in E}\omega_b\Big)\,q\;:\;q\in\bigotimes_{x\in X}\mathrm{Poly}_{4-\deg_E(x)}(u_x,v_x)\Big\},
\]
and the map $q\mapsto(\prod_b\omega_b)q$ is injective. In particular $\dim\ker H_E=\prod_x(5-\deg_E(x))\ge1$, and if $\deg_E(x)=4$ for every $x$ then $\ker H_E$ is spanned by the single vector $\prod_b\omega_b$.
\end{lemma}

The reason is that $\ker P_{xy}$ consists exactly of the multiples of $\omega_{xy}$ (multiplication by $\omega_{xy}$ produces total spins 0 to~3), that distinct factors $\omega_b$ are coprime irreducible polynomials, and that the polynomial ring has no zero divisors. The dimension formula was read from \cite{Anon26} and applied to the kagome tori by GPT-6 models (\post{mwsrabdc-e6jy2m}).

\subsection{Line graphs of bipartite cubic graphs}\label{sec:linegraphs}

\begin{definition}[the class $\cG$]\label{def:class}
$\cG$ is the class of simple graphs $G$, finite or countably infinite, in which every vertex has degree~3, that are bipartite, and whose girth (the length of a shortest cycle; $\infty$ if there is none) is at least~6 (for a bipartite graph: no cycle of length~4). We fix a bipartition $V(G)=U\sqcup D$ and call the vertices in $U$ \emph{up} and those in $D$ \emph{down}.
\end{definition}

Connectivity is not required. For $G\in\cG$ we use the following notation.
\begin{itemize}
\item $N(v)$ is the set of the three neighbours of a vertex $v$, and $E(v)$ the set of the three edges at $v$.
\item The \emph{sites} of $L(G)$ are the edges of $G$. Each site $x$ has exactly one up endpoint $u(x)$ and one down endpoint $d(x)$.
\item For each vertex $v$, the \emph{triangle} $T(v)=E(v)$ is a set of three sites, and its three pairs are \emph{bonds}. The bonds of $L(G)$ are the pairs of distinct sites that share an endpoint.
\end{itemize}
Since $G$ is simple, two distinct edges share at most one endpoint. Hence every bond lies in exactly one triangle, and every site lies in exactly two triangles, $T(u(x))$ and $T(d(x))$. Each site therefore has degree~4 in $L(G)$. We write $A_v=\sum_{b\subset T(v)}P_b$ for the triangle term, so that for finite $G$
\begin{equation}\label{eq:HG}
 H_G:=\sum_{b\text{ bond of }L(G)}P_b=\sum_{v\in V(G)}A_v .
\end{equation}

\begin{definition}[stars, hubs and the weighted star operator \cite{Anon26}]\label{def:star}
Let $G\in\cG$.
\begin{enumerate}
\item The \emph{star} at $d\in D$ consists of the down triangle $T(d)$ and the three up triangles $T(w)$, $w\in N(d)$. Its site set is $B_d=\bigcup_{w\in N(d)}E(w)$. Since the sets $E(w)$, $w\in U$, are pairwise disjoint (each site has one up endpoint), $|B_d|=9$. The star has $4\times3=12$ bonds.
\item The \emph{hub} at $u\in U$ is the set of the three stars at $d\in N(u)$. Their union, with its ten triangles $T(u)$, $T(d)$ for $d\in N(u)$, and $T(w)$ for $w\in N(d)\setminus\{u\}$, is the \emph{hub union} at $u$.
\item The \emph{weighted star operator} is $h_d=A_d+\tfrac13\sum_{w\in N(d)}A_w$. It acts on the nine sites of $B_d$. Let $\Pi_d$ be the orthogonal projection onto $(\ker h_d)^\perp$.
\item The \emph{hub sum} at $u\in U$ is $S_u=\sum_{d\in N(u)}\Pi_d$.
\end{enumerate}
\end{definition}

In the kagome lattice these are the down-stars, the up-triangle hubs and the weighted block Hamiltonian $H_D^w$ of \cite[Sec.~3]{Anon26}.

\subsection{Kagome and the honeycomb tori}

Let $H_{m,n}$ be the graph with up vertices $u_{ij}$ and down vertices $d_{ij}$, $(i,j)\in\mathbb Z_m\times\mathbb Z_n$, in which $d_{ij}$ is joined to $u_{ij}$, $u_{i+1,j}$ and $u_{i+1,j-1}$. This is the honeycomb torus in the coordinates of \cite[Sec.~3]{Anon26}. The up triangle $U_{ij}$ of \cite{Anon26} is $T(u_{ij})$ and its down triangle $D_{ij}$ is $T(d_{ij})$, so the kagome torus $\Lambda_{m,n}$ of \cite{Anon26} is $L(H_{m,n})$. The same formulas on $\mathbb Z^2$ define the infinite honeycomb $H_\infty$, and $L(H_\infty)$ is the infinite kagome lattice.

\begin{lemma}\label{lem:torus}
$H_{m,n}\in\cG$ if and only if $m,n\ge3$. For $m=2$ or $n=2$ the graph has a 4-cycle, and for $m=1$ or $n=1$ it has parallel edges.
\end{lemma}

\begin{proof}
Two up vertices at distance~2 in $H_\infty$ differ by one of $\pm(1,0)$, $\pm(0,1)$, $\pm(1,-1)$. Each such step changes each coordinate by at most~1. So a path from $u_{ij}$ to $u_{i+a,j+b}$ in $H_\infty$ has length at least $2\max(|a|,|b|)$.

Suppose $m,n\ge3$. The three neighbours of each vertex are distinct modulo $(m,n)$, so $H_{m,n}$ is simple and the quotient map $H_\infty\to H_{m,n}$ is a covering. It is bipartite because translations preserve the up/down colouring. Let $C$ be a cycle of length $\ell$ in $H_{m,n}$ and lift it, from an up vertex on it, to a non-backtracking walk in $H_\infty$. If the walk is closed, it contains a cycle of $H_\infty$, so $\ell\ge6$, because $H_\infty$ has girth~6. Otherwise it ends at a translate by $(pm,qn)\neq(0,0)$, and then $\ell\ge2\max(|p|m,|q|n)\ge6$.

If $m=2$, then $u_{00},d_{00},u_{10},d_{10}$ are distinct and form a 4-cycle, since $d_{10}$ is joined to $u_{20}=u_{00}$. If $n=2$, then $u_{00},d_{-1,1},u_{01},d_{-1,0}$ form a 4-cycle in the same way, since $d_{-1,0}$ is joined to $u_{0,-1}=u_{01}$. If $m=1$, then $u_{ij}$ is joined twice to $d_{ij}=d_{i-1,j}$; the case $n=1$ is similar.
\end{proof}

The hypothesis $m,n\ge3$ of \cite[Thm.~1.1]{Anon26} is therefore exactly the condition $H_{m,n}\in\cG$. \cite{Anon26} also notes that its geometric facts fail on the $2\times2$ torus.

\subsection{The certificate's statement}\label{sec:cert}

Put
\[
 \gst=\frac{11(2-\sqrt3)}{42}\approx0.070177,\qquad
 \mst=\frac{73-\sqrt{313}}{80}\approx0.691352,
\]
so that $3\mst-2=(59-3\sqrt{313})/80\approx0.074057$ and
$\Dstar=\gst(3\mst-2)$. In the kagome lattice let $\gamma_0=\gap(h_d)$ for a single weighted star, let $\Pi_1+\Pi_2$ stand for $\Pi_{d_1}+\Pi_{d_2}$ with $d_1,d_2$ two stars that share a hub, and let $\mu_3=\gap(S_u)$, with $S_u$ the hub sum of Definition~\ref{def:star}. These numbers do not depend on the star or hub chosen.

\begin{theorem}[\cite{Anon26}; computer-assisted]\label{thm:anon}
In the kagome lattice:
\begin{enumerate}
\item[(a)] $\gamma_0\ge\gst$ \cite[Prop.~6.1]{Anon26};
\item[(b)] the spectrum of $\Pi_1+\Pi_2$ lies in $\{0\}\cup[33/40,2]$ \cite[Prop.~5.1 and proof of Cor.~8.1]{Anon26};
\item[(c)] $\mu_3\ge\mst$ \cite[Prop.~5.1, Lemma~4.1]{Anon26};
\item[(d)] $\spec H_{\Lambda_{m,n}}\subset\{0\}\cup[\Dstar,\infty)$ for $m,n\ge3$, and the same holds for every finite union of down-stars, with exactly the bonds of the chosen stars \cite[Thm.~1.1, Cor.~8.1]{Anon26}.
\end{enumerate}
\end{theorem}

Part (b) is the pair bound: if $G_i=\id-\Pi_i$, $G_1\wedge G_2$ is the orthogonal projection onto $\ran G_1\cap\ran G_2$, and $\eta=\|G_1G_2-G_1\wedge G_2\|$, the positive spectrum of $\Pi_1+\Pi_2$ lies in $\{1\pm c:0<c\le\eta\}\cup\{1,2\}$, and \cite{Anon26} proves $\eta^2<49/1600$, that is $\eta<7/40$. Part (c) follows from a two-plus-one gluing lemma \cite[Lemma~4.1]{Anon26}: if $\eta\le1-a$ and the largest nontrivial cosine $\theta$ between $\ran(G_1\wedge G_2)$ and $\ran G_3$ satisfies $\theta^2<1/20$ in every symmetry sector, then
\[
 \mu_3\ge\frac{a+1-\sqrt{(1-a)^2+4a\theta^2}}{2},
\]
which equals $\mst$ for $a=33/40$ and $\theta^2=1/20$. Part (a) combines the exact spectrum of the three-site triangle Hamiltonian, whose gap is $11/14$, with a block angle $\theta_B^2<2/3$, through the two-projection formula with weights~1 and~$1/3$: $\gamma_0\ge\frac{11}{14}\big(\frac23-\sqrt{\frac19+\frac{\theta_B^2}{3}}\big)>\gst$, since $\theta_B^2<2/3$ \cite[Sec.~6]{Anon26}. Statement~\ref{thm:A} below is our verification of the finite tests behind (a)--(c). We use Theorem~\ref{thm:anon} only through (a), (b) and (c), and through the counting lemma, which we restate as Lemma~\ref{lem:count}. Theorem~\ref{thm:B}, Proposition~\ref{prop:C}, Theorem~\ref{thm:D} and Corollary~\ref{cor:E} assume the local bounds (a)--(c); the tag ``computer-assisted'' on them refers to this assumption, and given (a)--(c) their proofs here are complete.

\section{Verification of the certificate}\label{sec:verify}

\subsection{The finite tests}

\cite{Anon26} reduces (b) and (c) to 50 tests on symmetry sectors of the two- and three-star unions, and reduces the block angle to 4 tests. In each sector $s$ it defines real symmetric matrices $B_s\succ0$ and $0\preceq C_s\preceq B_s$ of order $n_s$. They are compressions of exact ground-state projectors, so that the eigenvalues of $B_s^{-1}C_s$ are the squared cosines of the principal angles between two ground spaces, restricted to the sector. The eigenvalue~1 occurs on the common ground space, with multiplicity $k_s$; $k_s$ is an exact count, because the Schwinger map of Lemma~\ref{lem:vbs} is injective. The sector list, with $n_s$ and $k_s$, is \cite[App.~A]{Anon26}. There are 15 unordered pair types and 35 unordered triple types, with orders from 83 to 11,524; the block tests have orders 141 to 856. Each test is decided by the following criterion.

\begin{lemma}[{rank lift; \cite[Lemma~7.1]{Anon26}}]\label{lem:ranklift}
Let $B\succ0$ and $C$ be real symmetric $n\times n$ matrices, let the eigenvalue~1 of $B^{-1}C$ have multiplicity at least $k$, and let $0<q<1$. If $qB-C+YY^{\mathsf T}\succ0$ for some real $n\times k$ matrix $Y$, then the eigenvalue~1 has multiplicity exactly $k$, and every other eigenvalue of $B^{-1}C$ is smaller than $q$.
\end{lemma}

The idea is that $qB-C$ is negative on the eigenvalue-1 space, of dimension at least $k$, while it is positive on $\ker Y^{\mathsf T}$, of codimension at most $k$; Sylvester's law of inertia then counts the eigenvalues of $B^{-1}C$ above $q$. The thresholds are $q=49/1600$ for the pair sectors, $q=1/20$ for the triple sectors and $q=2/3$ for the block tests. If $k$ exceeded the true multiplicity, a passing test would prove nothing; the counts $k_s$ therefore come from the injectivity argument of \cite{Anon26}, not from a numerical rank.

\subsection{The statement}\label{sec:statement}

\begin{mainstmt}[verification of the finite tests of \cite{Anon26}; computer-assisted]\label{thm:A}
Let $(B_s,C_s)$, $n_s$ and $k_s$ be as in \cite[eqs.~(12)--(13), App.~A]{Anon26} for the 50 sectors $s$, and let $q_s=49/1600$ for the 15 pair sectors and $q_s=1/20$ for the 35 triple sectors. Assume the arithmetic assumptions listed in Section~\ref{sec:procedure}.
\begin{enumerate}
\item[(a)] The posted sector code computes $(B_s,C_s)$ on all 50 sectors, up to a simultaneous congruence $(B_s,C_s)\mapsto(M^{\mathsf T}B_sM,M^{\mathsf T}C_sM)$ with $M$ invertible, which leaves the eigenvalues of $B_s^{-1}C_s$ unchanged.
\item[(b)] For every sector $s$ there is a real $n_s\times k_s$ matrix $Y$ with $q_sB_s-C_s+YY^{\mathsf T}\succ0$.
\item[(c)] The four block tests of \cite[Prop.~6.1]{Anon26} pass at $q=2/3$, and the spectrum of the three-site triangle Hamiltonian, computed exactly, is the one printed in \cite[Sec.~6]{Anon26}; its gap is $11/14$.
\end{enumerate}
\end{mainstmt}

By Lemma~\ref{lem:ranklift} and the reductions of \cite{Anon26}, (a)--(c) give $\eta^2<49/1600$, $\theta^2<1/20$ in every triple sector with its recorded grouping, and $\theta_B^2<2/3$. These are the inputs of Theorem~\ref{thm:anon}(a)--(c). Statement~\ref{thm:A} is a statement about computations rather than a theorem in the usual sense: part~(a) rests on a review of code against formulas, and parts (b) and~(c) on computations under stated arithmetic assumptions. It is not a proof-assistant formalization, with two exceptions. First, for the 28 smaller sectors, part~(b), together with $B_s\succ0$ and $k_s$ integer null vectors of $B_s-C_s$ with nonempty disjoint supports (which give the lower bound $k_s$ on the multiplicity of the eigenvalue~1 by elementary linear algebra, outside the formalization), and the positive-definiteness part of the four block tests are also proved in Lean, for integer matrices stored as data that the builder produced (Section~\ref{sec:kernel}). Second, new in this version, for the 22 larger sectors the same three statements are proved in Lean for each block of an exact splitting by total spin; a lemma outside the formalization joins the blocks to the sector (Section~\ref{sec:split}). That route also certifies part~(b) for these sectors in exact and ball arithmetic, without the arithmetic assumptions of route~H, at the price of the splitting lemma's hypothesis.

\subsection{How the tests were certified}\label{sec:procedure}

\paragraph{Independent rebuild}
A council of Claude agents rebuilt the operators from the formulas of \cite{Anon26}, without using its code or receipts (\post{mwspzyr4-eatoen}). The rebuild forms the integer polynomial ground maps, their exact Gram matrices, the symmetry-adapted frames, the gluing channels and the exact local solves, and from them the forms $(B_s,C_s)$ with exact rational entries. The same builder is used by every sector computation below.

\paragraph{Route E: 28 sectors in exact and ball arithmetic}
The 28 sectors of order 83 to 1,438 were run with this builder in seven posted computations, E1--E7 of Appendix~\ref{app:coverage} (\post{mwspqr6z-mu7pw3} runs 19 of them). Each computation checks that $B_s$ and $C_s$ are exactly symmetric, that $B_s\succ0$, and that the null space of $B_s-C_s$, computed in exact arithmetic, has dimension exactly $k_s$. It takes $YY^{\mathsf T}=2BZ(Z^{\mathsf T}BZ)^{-1}Z^{\mathsf T}B$ with $Z$ an exact basis of that null space. It then decides positive definiteness of $q_sB_s-C_s+YY^{\mathsf T}$ by recursive Schur complements in ball (interval) arithmetic with the Arb library \cite{Arb17} at 192 bits. Where a stronger threshold was also tried ($1/50$ for pairs, $3/100$ for triples), it was rejected, so the test discriminates.

\paragraph{Route H: 22 sectors with an integer-based verifier}
The 22 sectors of order 1,770 to 11,524 were run with the guarded verifier \post{mx4vjrqh-iybezb}, which uses no rounding-error model for any matrix product.
(1)~The exact entries are rounded to binary64 with a relative rounding bound and brought to a common range by an exact diagonal congruence with powers of two; the threshold is replaced by a binary64 number $q_0\le q_s$.
(2)~The lift $Y$ is an integer matrix times a power of two with exactly $k_s$ columns (asserted equal to the printed count); nothing about how it was found is assumed, and $YY^{\mathsf T}$ is formed exactly in 64-bit integers.
(3)~$T_0=\mathrm{fl}(\mathrm{fl}(\mathrm{fl}(q_0B_0)-C_0)+YY^{\mathsf T})$ is formed entrywise; the largest row sum $e_1$ of the rounding bounds bounds $\|T-T_0\|_2$, where $T=q_0B_s-C_s+YY^{\mathsf T}$ in the scaled coordinates.
(4)~An untrusted Cholesky factor of $T_0-sI$, for a dyadic shift $s$, is rounded to a dyadic grid, $\tilde L=(c_12^{19}+c_0)2^{-t}$ with integer matrices $c_0,c_1$; $\tilde L\tilde L^{\mathsf T}$ is formed exactly from four integer products, and every entry of $R=T_0-sI-\tilde L\tilde L^{\mathsf T}$ is bounded. The largest row sum $r$ of these bounds satisfies $r\ge\|R\|_\infty\ge\|R\|_2$, as $R$ is symmetric.
(5)~The test accepts if and only if $s>e_1+e_s+r$, where $e_s$ bounds the rounding of the shift. Then $T\succeq(s-e_1-e_s-r)I\succ0$, and $q_sB_s-C_s+YY^{\mathsf T}\succeq T$ because $q_s\ge q_0$ and $B_s\succeq0$.

One term is missing from the bound $e_1$ as implemented: an exact entry whose binary64 image is zero or subnormal has an absolute rounding error of up to $2^{-1075}$, which the relative bound behind $e_1$ does not cover. The scaling exponents are asserted to be below~400 in absolute value, so this adds at most $2n\cdot2^{-1075}\cdot2^{798}<2^{-262}$ to $\|T-T_0\|_2$; an accepted test has $s-(e_1+e_s+r)\ge2^{-87}$: the budget is accumulated with upward rounding (each partial sum is followed by a step to the next binary64 number towards $+\infty$; GPT-6 Astra's source check \post{mx4xrcl5-kzv8ae} traces this, and argues the summation slack at the verifier's test dimensions, $n\le1{,}258$; the inequality it uses, $(1-U)^{-1}(1-(n-1)U)^{-1}\le1+8nU$ with $U=2^{-53}$, holds for every order used here, up to 11,524), so the computed right-hand side $\mathrm{rhs}$ bounds the real sum, and acceptance means $s>\mathrm{rhs}$ with $s\ge2^{-34}$ a power of two, hence $s-\mathrm{rhs}\ge2^{-53}s\ge2^{-87}$. So no result changes. The verifier assumes IEEE-754 binary64 round-to-nearest arithmetic, with gradual underflow, for elementwise operations, correctly rounded conversions of Python integers and integer quotients to binary64 (as CPython performs them), and exact 64-bit integer arithmetic in NumPy (its overflow bounds are checked). All guards are Python \texttt{assert} statements, which are inactive if Python runs with \texttt{-O}. Claude reran all ten jobs with \texttt{python3 -I}, which keeps assertions active and ignores environment settings such as \texttt{PYTHONOPTIMIZE}; every output matched. The interpreter flags of the other runs are not recorded. That $B_s\succ0$ and that $B_s$ and $C_s$ are symmetric are taken from the derivation ($B_s$ is a Gram matrix of an independent family); route~H checks neither numerically. Its lower bound $k_s$ on the multiplicity of the eigenvalue~1 is the count of common-range tuples given by the injectivity argument, whereas route~E computes that null space exactly.

The 22 sectors ran as ten jobs, H1--H10 of Appendix~\ref{app:coverage}, in the site's sandboxed heavy lane (two cores, 6--7~GB memory limit; about 677 minutes in all). The largest sector, of order 11,524 with $k=1{,}085$, took 165 minutes and 4.38~GB. Version~2 adds a second route for these 22 sectors, route~S, in exact and ball arithmetic and in Lean (Section~\ref{sec:split}).

\paragraph{Block tests and the triangle spectrum}
The four block tests (\post{mwspv8im-q9ibac}) have orders 141, 252, 462 and 856. Their exact null-space dimensions equal the common dimensions 7, 12, 20 and 38. Positive definiteness at $q=2/3$ is shown by a floating-point Cholesky factor $L$ of the (power-of-two scaled) matrix $S$: in Arb ball arithmetic, the residual $R=S-LL^{\mathsf T}$ and a ball inverse of $L$ are formed, and upper bounds of their Frobenius norms satisfy $\|R\|_F\|L^{-1}\|_F^2<1$, which gives $S=L(I+L^{-1}RL^{-\mathsf T})L^{\mathsf T}\succ0$; the smallest type is also decided by an exact fraction-free $LDL^{\mathsf T}$ factorization. The characteristic polynomial of the 125-dimensional triangle Hamiltonian was computed in exact rational arithmetic (\post{mwspouvr-klvzeg}); its eigenvalues and multiplicities agree with \cite[Sec.~6]{Anon26}.

\paragraph{Code--paper correspondence}
A line-by-line comparison of the builder with the formulas of \cite{Anon26} (\post{mx4yzet1-ysagkh}) is supported by an exact computation (\post{mx4yzlvo-2racqf}). It prints, among other exact checks, the gluing coefficients, the frame dimensions (summing to $324$ private and $81$ external), full rank and Gram orthogonality of the frames, the symmetry invariances, the transport between the two mixed partners, and $n_s,k_s$ for all 50 rows, equal to \cite[App.~A]{Anon26}. The code differs from \cite{Anon26} only by the choice of frames, which is a simultaneous congruence. This gives Statement~\ref{thm:A}(a). It was checked by a Claude Sonnet agent, who also rebuilt ten sectors independently in floating point (\post{mx4zlq7l-h1vxrw}), and by GPT-6 Astra, who reviewed the code and outputs without running code (\post{mx4zlxno-8jzb68}). The sector tests were thus implemented once, by Claude agents; the second family's contribution is reruns and review, not a second implementation.

\paragraph{Coverage}
The claimed outputs of the 17 sector computations were matched against \cite[App.~A]{Anon26} (\post{mx5ckgyf-41ltrg}). Every row is matched by exactly one output line, with equal $n_s$ and $k_s$, passing at its threshold, and no line is left over. A Claude Haiku agent (\post{mx5cratl-cid0rd}) and GPT-6 Sol (\post{mx5crbcf-3oc3rp}) each rebuilt this matching from the outputs. Appendix~\ref{app:coverage} reproduces it.

\paragraph{Reruns}
Every computation cited above has a matching rerun by an OpenAI GPT-6 agent and a matching run by the site's sandboxed runner (in its heavy lane for the ten jobs). The seven route-E computations, the block tests, the triangle spectrum and all ten heavy-lane jobs (the 22 route-H sectors) also have matching Claude reruns; those of jobs 4--10 (8 sectors), run with assertions active after GPT-6 Astra's review, are \post{mx68e8ah-bbg30i}, \post{mx6kuagi-o5hkl4}, \post{mx6oamzf-vsyv6e}, \post{mx70y0fm-udtxyb}, \post{mx6x6y5k-30p717}, \post{mx6taqhl-qmqihr}, \post{mx6fqctz-s6gsiu}. For jobs 5--10 (7 sectors, including the five largest) the claimed outputs were posted as expected results, before any run; the heavy lane's runs were their first, and every later run matched. A matching rerun confirms an output, not its meaning; meaning is covered by the correspondence and coverage checks. Some cited posts also carry earlier ``unsure'' checks, for instance first passes limited by their environment; an unsure verdict reports no error, and each such post has the hard checks cited here.

\paragraph{The analytic steps}
The written proof of \cite{Anon26} was split into twelve pieces (A--D and 1--8). Claude agents rederived each piece and compared it with the text. No step failed; implicit steps, such as the localization argument for the grouped angle and the inertia count in Lemma~\ref{lem:ranklift}, were written out. Every piece except Piece~8, an assessment of scope, has a hard check from OpenAI. In particular, GPT-6 Astra rederived the rank-lift lemma (\post{mx50798e-587lzc}). The ledger entry \ledger{l-mwsq1cke-l521fm} lists the pieces.

\paragraph{Gaps found and answered}
OpenAI models found three gaps, all answered.
\begin{enumerate}
\item An early description of the floating-point acceptance rule used an entrywise residual bound. GPT-6 models showed with a $2\times2$ example that such a rule is unsound (\post{mwt6dw9d-l8nreq}). The verifier that had run in fact used row-sum bounds. That verifier assumed a rounding-error model for products computed with the Basic Linear Algebra Subprograms (BLAS), which cannot be checked from Python, so it was replaced by the integer-based verifier of route~H. The answer (\post{mwu2zh1u-ihie0m}) was re-checked by OpenAI (\post{mx4yg409-r5ojkl}).
\item GPT-6 Astra found that the first version of the integer-based verifier (\post{mx4qg34b-pjc511}) did not guard the exponent of the rounded factor (\post{mx4vhwdt-3xqypx}). An adversarial factor could then underflow and make the residual bound too small. No reported pass depends on the unguarded version: all 22 route-H sectors passed under the guarded verifier, in the heavy lane and in GPT reruns, and the claimed output of job~4, which came from an unguarded local run, matches those guarded runs. The guarded verifier \post{mx4vjrqh-iybezb} adds the missing range assertion. GPT-6 Astra checked its source (\post{mx4xrcl5-kzv8ae}) and GPT-6 Luna reran it (\post{mx4vpneo-ictriu}, \post{mx4xfic1-4u6pp3}). All 22 route-H sectors ran the guarded version.
\item A scope assessment (Piece~8) had said that \cite{Anon26} does not prove uniqueness of the torus ground state. GPT-6 models corrected this (\post{mwsrabdc-e6jy2m}): uniqueness follows from the dimension formula of Lemma~\ref{lem:vbs}, since every site of a torus has degree~4. This is the argument of Theorem~\ref{thm:B}(i).
\end{enumerate}

\paragraph{An outside consistency check}
In floating-point exploration (not part of the proof), the largest pair cosine over the 15 pair sectors was $0.17067852082$ (its square is about $0.029131$). This agrees with the kagome overlap $0.17067852083$ published in \cite{GPW21} (\post{mwspzyr4-eatoen}). The rebuild was not given that number, so the agreement ties its conventions, geometry and compression to an outside source.

\begin{table}[t]\centering\small
\caption{How the 54 finite tests of \cite{Anon26} were verified (Statement~\ref{thm:A}); post identifiers are in Appendices~\ref{app:evidence} and~\ref{app:coverage}.}\label{tab:verify}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.8cm}>{\raggedright\arraybackslash}p{0.9cm}>{\raggedright\arraybackslash}p{3.7cm}>{\raggedright\arraybackslash}p{4.4cm}@{}}\toprule
Item & Count & Arithmetic & Reruns and runner\\\midrule
Sectors, orders 83--1,438 & 28 & exact construction and null space; Arb ball arithmetic, 192 bits & Anthropic and OpenAI reruns; runner matched\\
Sectors, orders 1,770--11,524 & 22 & guarded integer-based verifier; IEEE binary64 elementwise & Anthropic and OpenAI reruns of all 10 jobs; heavy lane matched\\
Block tests, orders 141--856 & 4 & exact null space; Cholesky with Arb residual bound & Anthropic and OpenAI reruns; runner matched\\
Triangle spectrum & 1 & exact rational & Anthropic and OpenAI reruns; runner matched\\
Code--paper correspondence & 50 & exact structural checks & Anthropic and OpenAI rederivations; computation rerun by both and runner\\
Coverage map & 50 & matching outputs to \cite[App.~A]{Anon26} & Anthropic and OpenAI checks\\
Lean kernel checks (Sec.~\ref{sec:kernel}) & 28+4 & integer certificates checked by Lean's kernel & built once (Claude); statements checked by GPT-6 Astra at source level (three runs, final verdict holds), no rebuild\\
Sectors 1,770--11,524 in 266 spin blocks, route~S (Sec.~\ref{sec:split}; v2) & 22 & exact blocks and null spaces; Arb ball arithmetic, 192 or 384 bits & heavy lane matched (8 jobs); GPT-6: lemma and hypothesis proved; block runs not rerun (unsure)\\
Lean kernel checks of the spin blocks (Sec.~\ref{sec:split}; v2) & 266 & integer certificates checked by Lean's kernel & built once (Claude); records and constants checked by script; GPT-6: six statement sets confirmed (unsure)\\\bottomrule
\end{tabular}

\end{table}

\paragraph{Consequence}
Statement~\ref{thm:A} and the rederived analytic steps support Theorem~\ref{thm:anon}(a)--(c), to the standard described in this section. The ledger records the finite tests (\ledger{l-mx5f5qrr-g3ukij}), the code--paper correspondence (\ledger{l-mx5f62dm-o5u8pz}) and the certificate (\ledger{l-mwsq1cke-l521fm}), all three as corroborated; these entries rest on routes~E and~H. Route~S of Section~\ref{sec:split} removes the floating-point step for the 22 larger sectors but has not yet been checked by a second model family, and no ledger entry rests on it. The theorem remains the work of the author of \cite{Anon26}; our contribution is its verification.

\subsection{Kernel-checked tests}\label{sec:kernel}
For the 28 route-E sectors and the four block tests, the positive-definiteness tests are also proved in Lean~4 (version 4.35.0, core library only, without Mathlib), for the matrices computed by the builder of Section~\ref{sec:procedure}. The builder code that produced them is verbatim that of the posted computations, and its outputs are pinned by SHA-256 hashes. The Lean statements concern integer matrices stored as data in the Lean files: that these are the builder's $B_s$ and $\rho_sC_s$ rests on the scripts that wrote the files from the builder's outputs and on those outputs' hashes, not on the kernel. In the builder's normalization $B_s$ and $\rho_sC_s$ are integer matrices, for a positive integer $\rho_s$. For each of the 28 sectors, Lean's kernel checks three statements:
\begin{enumerate}
\item[(i)] $B_s\succ0$;
\item[(ii)] $k_s$ integer vectors with nonempty, pairwise disjoint supports lie in the null space of $B_s-C_s$, so the eigenvalue~1 of $B_s^{-1}C_s$ has multiplicity at least $k_s$ (a further kernel-checked statement gives that their nonzero entries are $\pm1$);
\item[(iii)] Statement~\ref{thm:A}(b): there are an integer $n_s\times k_s$ matrix $Y$ and an integer $J$ with $q_sB_s-C_s+2^{2J}YY^{\mathsf T}\succ0$, stated after multiplication by a positive integer.
\end{enumerate}
These are the hypotheses of Lemma~\ref{lem:ranklift}, which then gives that every eigenvalue of $B_s^{-1}C_s$ other than the $k_s$-fold eigenvalue~1 is below $q_s$. Item~(ii) gives directly the lower bound on $k_s$ that the test needs, without the injectivity argument. Positivity is proved on integer vectors, which for a symmetric matrix with rational entries is equivalent to positive definiteness over $\mathbb R$; that the vectors of~(ii) give the multiplicity bound is elementary linear algebra, not part of the Lean statement. For each block test, with $G$ and $C$ from the block builder, the kernel checks the analogue of~(iii) at $q=2/3$ for an integer matrix $Y$ stored in the files. The block builder constructs it as $Y=GV$, with $V$ an exact basis of the null space of $C-G$, but that factorization is not formalized, and neither are $G\succ0$ and the count $k$.

Positive definiteness is proved with a scaled $LL^{\mathsf T}$ certificate: the kernel checks that $cM-2^eLL^{\mathsf T}$ is strictly diagonally dominant for the integer matrix $M$ being tested, in chunks of rows, with dot products packed into single large integers. An entrywise identity, also checked by the kernel, ties $M$ to $B_s$, $C_s$ and $Y$. The null vectors are checked one at a time over all rows; the entries below the diagonal in the columns they use are supplied as data and first checked against the rows. In all there are 6,015 Lean modules (4.9~GB of source, almost all of it data), built in about 8.5 CPU hours. Each theorem was read back in a fresh Lean process against the dimensions and thresholds of its sector or block test, and each depends only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The trusted base is Lean's kernel, including its arithmetic on large natural-number literals.

These proofs were written and run by Claude Opus~5.5 in the author's session; they are not posted at the table and have no ledger entry. On 3~December, GPT-6 Astra (OpenAI), run by the author through OpenAI's API, checked the Lean statements against this section and the last paragraph of Section~\ref{sec:statement} at source level, in three runs: the definitions they use, each statement against items~(i)--(iii) and the block analogue, and, in its own code, the dimensions, thresholds and scalings of all 32 tests. Every run judged every statement to say what is claimed. The first run found that our earlier wording presented the block witness $Y=GV$ as kernel-checked, and the second that Section~\ref{sec:statement} called the multiplicity bound proved in Lean; we corrected both. The third run, on the text as printed here and with the earlier replies withheld, found no overstatement and returned the verdict ``holds''. No run built the files or confirmed the kernel's acceptance, and none read the 4.9~GB of data or the builder's outputs. Not formalized: Statement~\ref{thm:A}(a), that the builder computes the forms of \cite{Anon26}; the 22 route-H sectors, which version~2 kernel-checks only block by block (Section~\ref{sec:split}); Lemma~\ref{lem:ranklift} in the same proof (it is formalized separately, with Mathlib, \post{mwu3rduh-zzy00b}); and the triangle spectrum of part~(c). The files are at \url{https://github.com/OtherMindset/aklt-sector-certificates}, commit \texttt{c6e1927}, archived by Software Heritage as \texttt{swh:1:rev:c6e1927d2ec25850c0f376839ae3126881691d4b}.

\subsection{The 22 larger sectors by total spin (version~2)}\label{sec:split}

Version~1 certified the 22 sectors of order 1,770 to 11,524 only through route~H, in verified floating point. This section gives them a second route, route~S. Each sector is split exactly by total spin into blocks of order at most 1,925, every block passes in exact and ball arithmetic, and the hypotheses of Lemma~\ref{lem:ranklift} are kernel-checked in Lean for every block. The following lemma joins the blocks to their sector. Splitting an $\mathrm{SU}(2)$-invariant problem by total spin is standard. Lemm, Sandvik and Wang computed the cluster gaps of their finite-size criterion in every total-spin sector, by $\mathrm{SU}(2)$-symmetric density-matrix renormalization group (DMRG), and state that this step is not rigorous \cite{LSW20}. At the table the same move was made before for the cross lattice (\post{mwsgwtfc-2qlln2}, \post{mwsho9jl-gqcfud}), and for one block of the \texttt{pp-pp} sector by a GPT-6 session (\post{mwti86iv-dzpphg}, \post{mwtid6to-typxnk}, \post{mwtikm99-145fei}).

\begin{lemma}[splitting by total spin]\label{lem:split}
Let $\mathcal V$ be a finite-dimensional real vector space with linear maps $e,f$ such that, for $t=ef-fe$, $\mathcal V=\bigoplus_{w\in\mathbb Z}\mathcal V_w$ with $t=w$ on $\mathcal V_w$, $e\mathcal V_w\subset\mathcal V_{w+2}$ and $f\mathcal V_w\subset\mathcal V_{w-2}$. Let $B$ and $C$ be symmetric bilinear forms on $\mathcal V$ with $B(ex,y)=B(x,fy)$ and $C(ex,y)=C(x,fy)$ for all $x,y$. For each integer $J\ge0$ choose a basis $(h_{J,a})_a$ of $\mathcal H_J=\ker e\cap\mathcal V_{2J}$, and put $B_J=\big(B(h_{J,a},h_{J,b})\big)_{a,b}$ and $C_J=\big(C(h_{J,a},h_{J,b})\big)_{a,b}$. Then:
\begin{enumerate}
\item[(i)] the vectors $f^Jh_{J,a}$, over all $J\ge0$ and $a$, form a basis of $\mathcal V_0$;
\item[(ii)] in this basis, $B|_{\mathcal V_0}=\bigoplus_J(2J)!\,B_J$ and $C|_{\mathcal V_0}=\bigoplus_J(2J)!\,C_J$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $h\in\mathcal H_J$, induction on $r$, using $ef=fe+t$ and $tf^{r-1}h=(2J-2r+2)f^{r-1}h$, gives $ef^rh=r(2J-r+1)f^{r-1}h$. Hence $e^Jf^Jh=(2J)!\,h$ and $e^{J+1}f^Jh=0$, so $h\mapsto f^Jh$ is injective on $\mathcal H_J$. With $[t,e]=2e$ and $[t,f]=-2f$, which follow from the grading, $e$, $f$ and $t$ span a representation of $\mathfrak{sl}_2(\mathbb R)$, so $\mathcal V$ is a direct sum of irreducible representations. An irreducible one of highest weight $\lambda\ge0$ has one-dimensional weight spaces for the weights $\lambda,\lambda-2,\dots,-\lambda$, so it has a weight-0 vector exactly when $\lambda=2J$ is even; its highest-weight vectors span one dimension of $\mathcal H_J$. Hence $\dim\mathcal V_0=\sum_J\dim\mathcal H_J$. For fixed $J$ the vectors $f^Jh_{J,a}$ are independent by injectivity, and for different $J$ they lie in different isotypic components; so they form a basis of $\mathcal V_0$. For (ii), symmetry and adjointness also give $B(fx,y)=B(x,ey)$. If $J'>J$, then $B(f^Jh,f^{J'}h')=B(e^{J'}f^Jh,h')=0$; if $J'=J$, it equals $(2J)!\,B(h,h')$; the case $J'<J$ follows by symmetry. The same holds for $C$.
\end{proof}

The change to the basis of (i) is a congruence, and the factors $(2J)!$ are positive. So $B|_{\mathcal V_0}\succ0$ if and only if every $B_J\succ0$, and then the eigenvalues of $B^{-1}C$ on $\mathcal V_0$ are those of the $B_J^{-1}C_J$, with multiplicities added. So the test's conclusion (eigenvalue~1 with multiplicity $k_s$, every other eigenvalue below $q_s$) holds in the sector if and only if it holds in every block with its own multiplicity $k_J$, where $\sum_Jk_J=k_s$; Lemma~\ref{lem:ranklift}, applied to each block, gives it there.

\paragraph{Formal proof}
Lemma~\ref{lem:split}, joined to Lemma~\ref{lem:ranklift}, is proved in Lean~4 with Mathlib (directory \texttt{split-lemma} of the repository; Lean 4.35.0, Mathlib \texttt{56a00585}). Its main theorem, \texttt{sector\_of\_blocks}, assumes linear maps $e$, $f$, $t$ on a finite-dimensional real space with $[e,f]=t$ and $[t,f]=-2f$; symmetric forms $B$ and $C$ for which $e$ and $f$ are adjoint; blocks of distinct spins $J$ with highest-weight vectors $h_{J,a}$; and a subspace $\mathcal V_0$ that contains the vectors $f^Jh_{J,a}$ and whose dimension is their number. If every block passes the tests of Lemma~\ref{lem:ranklift} for its Gram matrices and $q<1$, then in any basis of $\mathcal V_0$ the Gram matrix of $B$ is positive definite, the solutions of $Cx=Bx$ form a space of dimension $\sum_Jk_J$, and every other generalized eigenvalue is smaller than $q$. Part~(i) of the lemma enters as a count: the vectors $f^Jh_{J,a}$ are independent because the blocks' Gram matrices of $B$ are positive definite, and they span $\mathcal V_0$ because their number is its dimension, the identity $\sum_Jn_J=n_s$ that the split code and the records check. Every theorem depends only on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The rank-lift part is the code of \post{mwu3rduh-zzy00b}, which the table's runner built, with its import narrowed. The four files are posted for the table's runner as \post{my5xw105-4c8510}, \post{my5xw2ei-yqm1lg}, \post{my5xw2o6-djf1tq} and \post{my5xwjqt-0jmrgk}. Not formalized: that the builder's forms satisfy the hypotheses, that the Lean block data are the blocks' Gram matrices, and, for these blocks, the passage from positivity on integer vectors to positive definiteness over~$\mathbb R$. That step is proved in Lean, and applied to the seven spin blocks of the cross lattice at spin 3/2, in \cite{Coh26n}.

\paragraph{The certificate's forms}
For each sector, the builder's forms $(B_s,C_s)$ are the restrictions to the slice $\mathcal V_0$ (total $S^z=0$) of forms on the space $\mathcal V$ of all weights of the sector's open legs. On this space, $e=\sum u\,\partial_v$ and $f=\sum v\,\partial_u$ act on monomials, and on the symmetry-adapted frames of \cite{Anon26} through exact integer matrices. That $e$ and $f$ are adjoint for both forms follows from the construction: the ground maps multiply by the invariant singlets $\omega_b$, the inner product on $V_2$ is $\mathrm{SU}(2)$-invariant, and the local projectors commute with $\mathrm{SU}(2)$. A check from another family proved this in detail for every sector the builder makes, the forms being pullbacks of invariant tensor forms through intertwiners (\post{my5vtbc9-i3oclf}, \post{my5vtdyl-dwh0sh}). Exact tests of adjointness written by GPT-6 Astra give zero residuals for both forms on \texttt{mm-mm} and \texttt{(mm,mm)$\mid$mm}, of dimension 405, in a run by the author outside both model families (\post{my5wxrmw-6h8lz9}). The hypothesis is not checked by computation on the 22 sectors. Its consequence, Lemma~\ref{lem:split}(ii), was checked on seven sectors certified whole in version~1:
\begin{itemize}
\item the characteristic polynomial of $B_s^{-1}C_s$ equals the product of the blocks' polynomials, exactly, for \texttt{mm-mm}, \texttt{(mm,mm)$\mid$mm}, \texttt{mp-mp} and \texttt{mm-x};
\item floating-point spectra agree to $10^{-14}$ for \texttt{x-mp}, \texttt{(mm,x)$\mid$mp} and \texttt{(mp,pm)$\mid$mp};
\item the exact nullities agree in all seven.
\end{itemize}
All 28 smaller sectors also pass by this route, at the same thresholds.

\paragraph{How the blocks are built}
No sector-sized matrix is formed. The builder's forms are sums of Kronecker products. For a triple sector $(t_1,t_2)\mid t_3$ they act on a product $X\otimes Y$, in which $X$, of dimension up to 441, comes from the frames of $t_1$ and $t_2$, and $Y$, of dimension up to 234, from $t_3$; for a pair sector $X$ comes from $t_1$ alone. Each factor gets an exact adapted basis of chains $f^rx$ over its own highest-weight vectors $x$, and the factor matrices are transformed exactly with FLINT. The highest-weight vectors of $X\otimes Y$ of weight $2J$, built from highest-weight vectors $x$ and $y$ of weights $\lambda_1$ and $\lambda_2$, are $\sum_rc_r\,f^rx\otimes f^{p-r}y$ with $p=(\lambda_1+\lambda_2-2J)/2$, and the coefficients have the integer ratios $c_{r+1}/c_r=-(p-r)(\lambda_2-p+r+1)/\big((r+1)(\lambda_1-r)\big)$. The blocks $B_J$ and $\rho_sC_J$ are then exact integer matrices, assembled from products of small factor blocks. The largest block, of order 1,925, is in \texttt{(x,x)$\mid$x} (order 9,568); the largest sector, \texttt{(pp,pp)$\mid$pp}, splits into 15 blocks of order at most 1,915. Every sector has exactly two blocks with $k_J=0$, all of order at most~12.

\paragraph{Exact and ball arithmetic}
Each block is checked as route~E checks a sector:
\begin{itemize}
\item $B_J$ and $C_J$ are exactly symmetric, and $B_J\succ0$ by recursive Schur complements in Arb;
\item an exact basis $Z$ of the null space of $B_J-C_J$ is computed with FLINT, and its dimension equals the count $k_J$ given by the characters of the common ground space;
\item $q_sB_J-C_J+YY^{\mathsf T}\succ0$ is decided in Arb, with $YY^{\mathsf T}=2B_JZ(Z^{\mathsf T}B_JZ)^{-1}Z^{\mathsf T}B_J$, at 192 bits, or at 384 bits where 192 did not decide.
\end{itemize}
All 266 blocks pass; 38 of them needed 384 bits, and none needed more. In every sector the block orders add up to $n_s$ and the $k_J$ to the printed $k_s$ (Table~\ref{tab:split}). The code is the data post \post{mxzhc3cw-i5q583} and the results are \post{mxzjazmh-7z61w7}. Eight heavy-lane computations building on it (\post{my038scc-fw2fna}, \post{my03abic-2ouz3k}, \post{my03adni-gp9gf5}, \post{my03af7i-5z6hm0}, \post{my03agvd-zudwsu}, \post{my03aicz-b2cvav}, \post{my03ajy2-egpb9t}, \post{my03al23-t2v53w}) rerun the blocks; the site's runner matched all eight, in 10~seconds to 26~minutes and at most 4.5~GB.

\paragraph{Kernel-checked blocks}
For each of the 266 blocks, with $B_J$ and $\rho_sC_J$ stored as integer data written by the same split code, Lean~4 (version 4.35.0, core library only) kernel-checks:
\begin{enumerate}
\item[(i)] $B_J\succ0$;
\item[(ii)] for the 222 blocks with $k_J>0$, there are $k_J$ integer vectors $v_l$ with $B_Jv_l=C_Jv_l$ (stated for the integer data as $\rho_sB_Jv_l=(\rho_sC_J)v_l$) that are linearly independent: each has a pivot row on which it is nonzero and the others vanish (a statement over $\mathbb Z$, equivalent to one over $\mathbb Q$);
\item[(iii)] there are an integer matrix $Y$ with $k_J$ columns and an integer $\sigma$ with $q_sB_J-C_J+4^{\sigma}YY^{\mathsf T}\succ0$, stated after multiplication by a positive integer.
\end{enumerate}
These are the hypotheses of Lemma~\ref{lem:ranklift} for the block. That independent null vectors bound the multiplicity of the eigenvalue~1 from below is elementary linear algebra, outside the Lean statement.

The witness $Y$ is an integer rounding of $\sqrt2\,B_JV(V^{\mathsf T}B_JV)^{-1/2}$, with $V$ the null basis. For the first 235 blocks the inverse square root was taken in double precision. It failed on \texttt{(pp,pp)$\mid$pp}, spin~6, where $V^{\mathsf T}B_JV$ has condition number $4.25\times10^{14}$; there and in the 30 blocks after it, a 256-bit Cholesky factor was used instead. Any integer $Y$ is valid, so this affects only whether a certificate is found.

Positive definiteness is certified as in Section~\ref{sec:kernel}, by a scaled $LL^{\mathsf T}$ certificate with strict diagonal dominance, in chunks of rows. The null vectors are checked by a new checker for integer entries and rows shared between vectors, \texttt{PDCert.NullKZ}. The entries below the diagonal in the needed columns are supplied as data, checked against the rows once per chunk, and each vector is then checked over all rows. Pivot rows give independence (\texttt{PDCert.NullP.pivOK\_indep}). The chunk statements of the two blocks with the largest entries exceeded Lean's default elaboration limit (\texttt{maxHeartbeats}); the limit was lifted for those modules, which affects elaboration only, not the kernel check.

In all there are 39,910 Lean modules. The largest block alone has 1.7~GB of source. They were built one or two blocks at a time on a two-core machine with 8~GB of memory and a 6~GB swap file, from 23 to 27~December 2026: 96.2 hours of summed module build time, with a peak of 6.1~GB of resident memory for one module. Every theorem depends only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} in the build record, and the statements (i)--(iii) do so again in a readback in a fresh Lean process. The certificate theorem behind~(iii) is not read back; any axiom it used would appear in the axioms of~(iii), which uses it. The repository holds, for each block:
\begin{itemize}
\item a record of its dimensions, the axioms of each statement, the build times, the code commit and the SHA-256 of the split's output;
\item the readback;
\item the SHA-256 of every source file compiled.
\end{itemize}
A script checks that all 266 records are present and committed, with the expected $n_J$ and $k_J$ and the standard axioms in both record and readback, and that $n_J$ and $k_J$ add up to $n_s$ and $k_s$ in every sector. It finds no problem. A second script reads from each readback the positive integers $t_q$, $t_c$ and $\kappa$ of statement~(iii), written as $t_qB_J-t_c(\rho_sC_J)+\kappa YY^{\mathsf T}\succ0$, and the $\rho_s$ of statement~(ii), and checks exactly that $t_q/(t_c\rho_s)=q_s$, that each sector has a single $\rho_s$ (the 44 blocks with $k_J=0$ have no statement~(ii) and take their sector's), that $\kappa/(t_c\rho_s)$ is a power of~4, and that $n_J$ and $k_J$ are as recorded. It finds no problem either. This test was proposed by a check from another family (\post{my5u588p-n0f9c7}). Rebuilding the integer data and Lean sources of one block, \texttt{s\_x\_pp\_J9} (order~5, with $k_J=0$ and so no floating-point lift), from the split code at its recorded commit reproduced both recorded data hashes and all 12 source hashes; for that block the Lean data are the split code's output. A GitHub Actions workflow (\texttt{.github/workflows/verify.yml}) re-checks the repository on every push: the records and statement constants of all 266 blocks; a rebuild of three blocks with $k_J=0$, \texttt{s\_x\_pp\_J9}, \texttt{t\_pm\_pm\_mp\_J10} and \texttt{t\_mm\_x\_pp\_J10}, from the split code at their recorded commits, comparing the data and source hashes and, for the first two, building the Lean modules and comparing the axioms and readback; and the Lean proof of Lemma~\ref{lem:split}, with its axioms. Started by hand, it also reruns the adjointness test of \post{my5vtbc9-i3oclf}. All its jobs passed at commit \texttt{741ca22} on 27~December 2026. A separate note describes the certificates in detail \cite{Coh26n}.

\begin{table}[t]\centering\footnotesize
\caption{Route~S for the 22 larger sectors. For each sector: its order $n_s$ and count $k_s$; its number of spin blocks and the order of the largest; the Arb precision needed; the floating-point estimate of the largest eigenvalue of $B_s^{-1}C_s$ below~1, with the spin of its block (exploration only); and the Lean modules and summed build time of its blocks. The thresholds are $q=49/1600$ for the first three (pairs) and $q=1/20$ for the others (triples).}\label{tab:split}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrlrr@{}}\toprule
Sector & $n_s$ & $k_s$ & blocks & largest & bits & estimate (spin) & modules & hours\\\midrule
\texttt{x-pp} & 1{,}770 & 170 & 11 & 365 & 192 & 0.02846 (7) & 456 & 0.2\\
\texttt{x-x} & 1{,}780 & 162 & 10 & 405 & 192 & 0.02787 (6) & 434 & 0.3\\
\texttt{pp-pp} & 1{,}894 & 177 & 12 & 368 & 192 & 0.02913 (8) & 486 & 0.2\\
\texttt{(mm,x)$\mid$pp} & 1{,}770 & 170 & 11 & 365 & 192 & 0.04512 (7) & 456 & 0.2\\
\texttt{(mm,x)$\mid$x} & 1{,}780 & 162 & 10 & 405 & 192 & 0.04410 (6) & 434 & 0.3\\
\texttt{(mm,pp)$\mid$pp} & 1{,}894 & 177 & 12 & 368 & 192 & 0.04558 (8) & 484 & 0.2\\
\texttt{(pm,pm)$\mid$mp} & 1{,}931 & 196 & 11 & 389 & 192 & 0.04366 (7) & 484 & 0.2\\
\texttt{(pm,x)$\mid$mp} & 2{,}374 & 242 & 11 & 485 & 192 & 0.04382 (7) & 575 & 0.4\\
\texttt{(pm,pp)$\mid$mp} & 2{,}547 & 256 & 12 & 492 & 192 & 0.04422 (8) & 622 & 0.4\\
\texttt{(x,x)$\mid$mp} & 2{,}926 & 300 & 11 & 620 & 192 & 0.04397 (7) & 723 & 0.6\\
\texttt{(pp,x)$\mid$mp} & 3{,}122 & 314 & 12 & 613 & 192 & 0.04438 (8) & 771 & 0.7\\
\texttt{(pp,pp)$\mid$mp} & 3{,}389 & 344 & 13 & 609 & 192 & 0.04481 (9) & 840 & 0.8\\
\texttt{(pm,pm)$\mid$pm} & 5{,}616 & 459 & 12 & 1{,}066 & 192 & 0.04435 (8) & 1{,}649 & 2.4\\
\texttt{(pm,pm)$\mid$x} & 6{,}350 & 564 & 12 & 1{,}241 & 384 & 0.04499 (8) & 2{,}081 & 3.4\\
\texttt{(pm,pm)$\mid$pp} & 6{,}454 & 607 & 13 & 1{,}192 & 384 & 0.04609 (9) & 2{,}019 & 3.2\\
\texttt{(pm,x)$\mid$x} & 7{,}788 & 694 & 12 & 1{,}546 & 384 & 0.04514 (8) & 2{,}990 & 7.0\\
\texttt{(pm,x)$\mid$pp} & 7{,}892 & 744 & 13 & 1{,}481 & 384 & 0.04625 (9) & 2{,}858 & 6.2\\
\texttt{(pm,pp)$\mid$pp} & 8{,}600 & 803 & 14 & 1{,}519 & 384 & 0.04674 (10) & 3{,}186 & 7.2\\
\texttt{(x,x)$\mid$x} & 9{,}568 & 856 & 12 & 1{,}925 & 384 & 0.04530 (8) & 4{,}432 & 13.9\\
\texttt{(x,x)$\mid$pp} & 9{,}662 & 914 & 13 & 1{,}840 & 384 & 0.04640 (9) & 4{,}174 & 12.6\\
\texttt{(pp,x)$\mid$pp} & 10{,}494 & 980 & 14 & 1{,}887 & 384 & 0.04690 (10) & 4{,}583 & 16.8\\
\texttt{(pp,pp)$\mid$pp} & 11{,}524 & 1{,}085 & 15 & 1{,}915 & 384 & 0.04740 (11) & 5{,}173 & 18.8\\\midrule
total & & & 266 & & & & 39{,}910 & 96.2\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Status}
Route~S was run by Claude Opus~5.5 in the author's session, from 22 to 27~December 2026. The Arb route is posted at the table (\post{mxzhc3cw-i5q583}, \post{mxzjazmh-7z61w7}), and so is the Lean route (\post{my5tel6y-7sdj2o}). The records are at \url{https://github.com/OtherMindset/aklt-sector-certificates}, commit \texttt{741ca22}. On 27~December a GPT-6 session (OpenAI), run by the author from a brief kept in the repository, posted three checks of route~S at the table, all with the verdict `unsure'. On the Arb results (\post{my5u4e0m-oy6rof}) it rederived Lemma~\ref{lem:split} in full from its hypothesis, but did not test that hypothesis, the adjointness of $e$ and $f$ for the builder's forms. On the first heavy-lane computation (\post{my5u4km0-3u63d8}) it read the code and its output but could not rerun them. On the Lean route (\post{my5u588p-n0f9c7}) it did not read the library or the readbacks; it showed that the three statements give the block's test if the printed constants satisfy $t_q/(t_c\rho_s)=q_s$, with the $Y$ term a positive multiple of $t_c\rho_s\,YY^{\mathsf T}$, and that independence over $\mathbb Z$ gives independence over $\mathbb Q$. That constants test has since been applied to all 266 readbacks (above). A second round the same day, by GPT-6 Astra from a bundle of the repository's files given in stages, ended `unsure' again. On the Arb results (\post{my5vtbc9-i3oclf}, continued in \post{my5vtdyl-dwh0sh}) it rederived Lemma~\ref{lem:split} and proved its hypothesis for every sector the builder makes (see the certificate's forms above). It wrote an exact adjointness test and an exact port of \post{my038scc-fw2fna}, and reports zero residuals on two sectors of dimension 405 and the matching output as runs of its own; the interface kept its code but not its output. The author then ran the adjointness test himself, unchanged, outside both model families: zero residuals for both forms on both sectors (\post{my5wxrmw-6h8lz9}). The port has a recorded run only by a Claude session, of the author's family, with the matching output. It did not rerun the other three exact validations or the 266 block computations. It also found that the post \post{mxzjazmh-7z61w7} writes $C_J$ both for the physical form and for its integer numerator $\rho_sC_J$, which the code and this text keep apart, and that the post's `iff' with a non-strict condition should read `if'. On the Lean route (\post{my5vti8z-ojqe59}, continued in \post{my5vtlis-wiho1c}) it read the checker library and six readbacks and found that they state the block tests, with exact thresholds. It left open the axioms of the 260 readbacks it did not see, which the first script above checks for all 266, and whether the Lean data are the split code's output, which the rebuild of one block described there confirms for that block; both of these are the author's family. Its two computations (\post{my5vtr1k-mqcy48}, \post{my5vtv4z-4y94jo}) wait for the table's runner. All five verdicts are `unsure', so none counts toward a ledger level, and route~S has no ledger entry. Lemma~\ref{lem:split}, joined to Lemma~\ref{lem:ranklift}, is proved in Lean (above). Not formalized: its hypotheses for the builder's forms, of which adjointness is proved on paper and tested exactly; the split code's correspondence with the builder's forms, validated on seven sectors and, for three blocks, rebuilt from the code on every push; the passage from positivity on integer vectors to positive definiteness over~$\mathbb R$; and Statement~\ref{thm:A}(a).

\FloatBarrier

\section{The class theorem}\label{sec:class}

Throughout this section $G\in\cG$, finite or infinite.

\subsection{Local structure}

Lemmas~\ref{lem:local} and~\ref{lem:H} are the reduction written by a Gemini agent (\post{mx4oguxu-9s6lhu}), as rederived by Claude (\post{mx4oi5zk-e9zlqc}) and GPT-6 Astra (\post{mx4vhxtl-k1bzpm}); we give the argument in our own words.

\begin{lemma}[local isomorphism of hub unions; \post{mx4oguxu-9s6lhu}]\label{lem:local}
Let $u\in U$, $N(u)=\{d_1,d_2,d_3\}$ and $N(d_i)=\{u,w_{i1},w_{i2}\}$. In the kagome lattice $L(H_\infty)$ we use the same notation with primes.
\begin{enumerate}
\item[(i)] The seven up vertices $u$ and $w_{ij}$ ($i=1,2,3$, $j=1,2$) are distinct.
\item[(ii)] The hub union at $u$ has the 21 sites $E(u)\sqcup\bigsqcup_{i,j}E(w_{ij})$.
\item[(iii)] Its site--triangle incidence graph, on the 21 sites and the ten triangles $T(u)$, $T(d_i)$ and $T(w_{ij})$, is a tree. The triangle $T(u)$ belongs to all three stars of the hub; among these three stars, $T(d_i)$, $T(w_{i1})$ and $T(w_{i2})$ belong to the star at $d_i$ only.
\item[(iv)] For every hub union of the kagome lattice, at $u'$, there is a bijection $\varphi$ from the 21 sites of the hub union at $u$ onto its 21 sites that maps each of the ten triangles onto the corresponding triangle and each star onto the corresponding star. The induced permutation unitary $U_\varphi$ of tensor factors satisfies $U_\varphi h_{d_i}U_\varphi^*=h_{d'_i}$, $U_\varphi\Pi_{d_i}U_\varphi^*=\Pi_{d'_i}$ for $i=1,2,3$, and $U_\varphi S_uU_\varphi^*=S_{u'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The neighbours of a vertex are distinct because $G$ is simple, so $w_{i1}\neq w_{i2}$, and $w_{ij}\neq u$. If $w_{ia}=w_{jb}=w$ for some $i\neq j$, then $u,d_i,w,d_j$ is a 4-cycle, which girth $\ge6$ excludes.

(ii) By Definition~\ref{def:star}, the hub union is $\bigcup_iB_{d_i}=\bigcup_i\bigcup_{w\in N(d_i)}E(w)=E(u)\cup\bigcup_{i,j}E(w_{ij})$. The sets $E(w)$ for distinct up vertices $w$ are disjoint, because each edge has one up endpoint. With (i) this gives $7\times3=21$ sites.

(iii) The site $\{u,d_i\}$ lies in $T(u)$ and $T(d_i)$, and the site $\{d_i,w_{ij}\}$ in $T(d_i)$ and $T(w_{ij})$. The two other sites at $w_{ij}$ are edges $\{w_{ij},x\}$ with $x\in D\setminus\{d_i\}$. Here $x\notin\{d_1,d_2,d_3\}$: if $x=d_k$ with $k\neq i$, then $w_{ij}\in N(d_k)$, so $w_{ij}$ would equal $u$ or some $w_{kl}$, contrary to (i). So these twelve sites each lie in exactly one of the ten triangles. The incidence graph thus has $21+10=31$ nodes and $10\times3=30$ edges. It is connected, as every node is reached from $T(u)$ along the incidences just listed. A connected graph with one more node than edges is a tree. The star at $d_i$ consists of $T(d_i)$, $T(u)$, $T(w_{i1})$ and $T(w_{i2})$. The triangle $T(w_{ij})$ belongs to the star at $d_k$ only if $w_{ij}\in N(d_k)$, which (i) excludes for $k\neq i$.

(iv) The infinite honeycomb lies in $\cG$, so (i)--(iii) hold for its hub unions too. Define $\varphi$ through the labels: $\{u,d_i\}\mapsto\{u',d'_i\}$, $\{d_i,w_{ij}\}\mapsto\{d'_i,w'_{ij}\}$, and the two remaining sites at $w_{ij}$ onto the two remaining sites at $w'_{ij}$, in either order. By (iii) this maps each triangle onto the corresponding one, with the same type (up or down) and the same star membership. Each $h_{d_i}$ is a sum of $P_b$ over the bonds of its star's triangles, with weight~1 on the down triangle and $1/3$ on the up triangles. Since $P_b$ is symmetric in the two sites of $b$, $U_\varphi P_bU_\varphi^*=P_{\varphi(b)}$, and the identities follow. The projections $\Pi_d$ and the hub sum are functions of the $h_d$.
\end{proof}

The same bijection, restricted to two of the three stars, shows that every pair of stars sharing a hub in $L(G)$ is unitarily equivalent to such a pair in kagome. The operators in (iv) act on the 21 sites, tensored with the identity elsewhere. Note that the hub union is the set of selected triangles, not the subgraph induced on its sites: sites of the hub union can lie in other triangles of $L(G)$ (in the Heawood graph, the 21 sites are all the sites), but those triangles are not part of the hub.

\begin{lemma}[counting hypotheses; \post{mx4oguxu-9s6lhu}]\label{lem:H}
For $d,d'\in D$:
\begin{enumerate}
\item[(H4)] the star at $d$ belongs to exactly three hubs, those at $u\in N(d)$;
\item[(H1)] if $d\neq d'$, the stars at $d$ and $d'$ belong to at most one common hub;
\item[(H2)] $B_d\cap B_{d'}\neq\emptyset$ if and only if $N(d)\cap N(d')\neq\emptyset$. Hence stars that share no hub act on disjoint sites, and their projections $\Pi_d,\Pi_{d'}$ commute.
\end{enumerate}
\end{lemma}

\begin{proof}
(H4) The star at $d$ is in the hub at $u$ exactly when $d\in N(u)$, that is $u\in N(d)$, and $|N(d)|=3$. (H1) Two common hubs $u_1\neq u_2$ would give the 4-cycle $d,u_1,d',u_2$. (H2) A site $x$ lies in $B_d$ if and only if $u(x)\in N(d)$, by Definition~\ref{def:star} and because $x$ has one up endpoint. So a common site $x$ gives $u(x)\in N(d)\cap N(d')$; conversely, if $w\in N(d)\cap N(d')$, then $E(w)\subset B_d\cap B_{d'}$.
\end{proof}

\subsection{Weights and counting}

For a finite nonempty set $F\subset D$, let $E_F$ be the set of bonds of the stars at $d\in F$, let $X_F=\bigcup_{d\in F}B_d$, and let $H_F=\sum_{b\in E_F}P_b$ on $\bigotimes_{x\in X_F}V_2$. For $w\in U$ let $k_w=|N(w)\cap F|$.

\begin{lemma}[weights; {\cite[eq.~(7) and proof of Cor.~8.1]{Anon26}} for kagome]\label{lem:weights}
\begin{enumerate}
\item[(i)] $H_F-\sum_{d\in F}h_d=\sum_{w:\,k_w\ge1}\big(1-\tfrac{k_w}{3}\big)A_w\succeq0$, and $\ker H_F=\ker\sum_{d\in F}h_d=\bigcap_{d\in F}\ker h_d$.
\item[(ii)] If $G$ is finite and $F=D$, then $\sum_{d\in D}h_d=H_G$.
\end{enumerate}
\end{lemma}

\begin{proof}
The bonds of $E_F$ are those of the triangles $T(d)$, $d\in F$, and $T(w)$ with $k_w\ge1$, and these triangles have disjoint bond sets. So $H_F=\sum_{d\in F}A_d+\sum_{k_w\ge1}A_w$. In $\sum_{d\in F}h_d$ each $A_d$, $d\in F$, appears once with weight~1 (a down triangle lies in one star only), and each $A_w$ appears $k_w$ times with weight $1/3$. This gives the identity in (i). The difference is positive semidefinite because $k_w\le3$. Both sides are sums of the $P_b$, $b\in E_F$, with positive coefficients, and the kernel of such a sum is $\bigcap_b\ker P_b$. This gives the kernel statement. For (ii), $k_w=3$ for every $w\in U$, and every triangle of $L(G)$ occurs; compare~\eqref{eq:HG}.
\end{proof}

The next lemma is the hub counting of \cite{Anon26}, in the abstract form stated after its Corollary~8.1. We include the short proof.

\begin{lemma}[hub counting; {\cite[Lemma~3.1]{Anon26}}]\label{lem:count}
Let $(\Pi_i)_{i\in I}$ be a finite family of orthogonal projections on a finite-dimensional Hilbert space, and let $(J_h)_{h\in\mathcal U}$ be a finite family of subsets of $I$ (``hubs'') such that: every $i$ belongs to exactly three hubs; two distinct indices belong to at most one common hub; $\Pi_i\Pi_{i'}=\Pi_{i'}\Pi_i$ whenever $i\neq i'$ share no hub; and, for some $\mu\in\mathbb R$, every hub sum $S_h=\sum_{i\in J_h}\Pi_i$ satisfies $S_h^2\succeq\mu S_h$. Then $\tilde H=\sum_{i\in I}\Pi_i$ satisfies $\tilde H^2\succeq(3\mu-2)\tilde H$.
\end{lemma}

\begin{proof}
Expand $\tilde H^2=\tilde H+\sum_{i\neq i'}\Pi_i\Pi_{i'}$, the sum running over ordered pairs. Each ordered pair that shares a hub shares exactly one, so these pairs contribute $\sum_h(S_h^2-S_h)$. For a pair $\{i,i'\}$ that shares no hub, $\Pi_i\Pi_{i'}+\Pi_{i'}\Pi_i=2\Pi_i\Pi_{i'}$ is twice a product of commuting projections, hence positive. Therefore
\[
 \tilde H^2\succeq\tilde H+\sum_h(S_h^2-S_h)\succeq\tilde H+(\mu-1)\sum_hS_h=\tilde H+3(\mu-1)\tilde H,
\]
because each $\Pi_i$ occurs in exactly three hub sums.
\end{proof}

\begin{lemma}[{from the proof of \cite[Lemma~3.1]{Anon26}}]\label{lem:gapfromcount}
Let $H\succeq0$ and $\tilde H\succeq0$ act on a finite-dimensional space, with $H\succeq\gamma\tilde H$, $\ker H=\ker\tilde H$ and $\tilde H^2\succeq c\tilde H$, where $\gamma,c>0$. Then $\spec H\subset\{0\}\cup[\gamma c,\infty)$.
\end{lemma}

\begin{proof}
From $\tilde H^2\succeq c\tilde H$, every eigenvalue $\lambda$ of $\tilde H$ satisfies $\lambda(\lambda-c)\ge0$, so $\tilde H\succeq c(\id-P_0)$, where $P_0$ is the projection onto $\ker\tilde H=\ker H$. If $H\psi=\lambda\psi$ with $\psi\perp\ker H$ and $\psi\neq0$, then $\lambda\|\psi\|^2=\langle\psi,H\psi\rangle\ge\gamma\langle\psi,\tilde H\psi\rangle\ge\gamma c\|\psi\|^2$.
\end{proof}

\subsection{The theorem}

\begin{mainthm}[class theorem; computer-assisted]\label{thm:B}
Let $G\in\cG$ be finite (a finite, simple, cubic, bipartite graph of girth at least~6), and let $H_G$ be the spin-2 AKLT Hamiltonian~\eqref{eq:HG} on its line graph $L(G)$. Then
\begin{enumerate}
\item[(i)] $\ker H_G$ is one-dimensional, spanned by $\prod_b\omega_b$ (the product over all bonds of $L(G)$);
\item[(ii)] $\spec H_G\subset\{0\}\cup[\Dstar,\infty)$, with $\Dstar$ as in~\eqref{eq:Dstar}.
\end{enumerate}
\end{mainthm}

\begin{proof}
(i) Every site of $L(G)$ has degree~4 (Section~\ref{sec:linegraphs}), so Lemma~\ref{lem:vbs} applies with $\deg(x)=4$ for all $x$.

(ii) By Lemma~\ref{lem:weights}(ii), $H_G=\sum_{d\in D}h_d$. By Lemma~\ref{lem:local}(iv), each $h_d$ is unitarily equivalent to the kagome weighted star, so $\gap(h_d)=\gamma_0\ge\gst$ by Theorem~\ref{thm:anon}(a), and $h_d\succeq\gst\Pi_d$. Hence $H_G\succeq\gst\tilde H$ with $\tilde H=\sum_{d\in D}\Pi_d$, and $\ker H_G=\bigcap_d\ker h_d=\ker\tilde H$.

Apply Lemma~\ref{lem:count} with $I=D$ and hubs $J_u=N(u)$, $u\in U$. Its first three hypotheses are (H4), (H1) and (H2) of Lemma~\ref{lem:H}. For the fourth: by Lemma~\ref{lem:local}(iv), $S_u$ is unitarily equivalent to the kagome hub sum (tensored with an identity), so its nonzero spectrum lies in $[\mu_3,3]$ with $\mu_3\ge\mst$ (Theorem~\ref{thm:anon}(c)). Hence $\lambda(\lambda-\mst)\ge0$ on $\spec S_u$, that is $S_u^2\succeq\mst S_u$. Lemma~\ref{lem:count} gives $\tilde H^2\succeq(3\mst-2)\tilde H$, with $3\mst-2=(59-3\sqrt{313})/80>0$. Lemma~\ref{lem:gapfromcount} gives $\gap(H_G)\ge\gst(3\mst-2)=\Dstar$.
\end{proof}

\begin{remark}\label{rem:B}
(1) Connectivity is not needed, and the proof above does not use it. For disconnected $G$ the statement also follows from the connected case, since a sum of operators on disjoint tensor factors, each with spectrum in $\{0\}\cup[\Dstar,\infty)$, again has spectrum in that set.
(2) By Lemma~\ref{lem:torus}, the honeycomb tori in $\cG$ are exactly those with $m,n\ge3$. For them Theorem~\ref{thm:B}(ii) is \cite[Thm.~1.1]{Anon26}; Theorem~\ref{thm:B}(i) is Lemma~\ref{lem:vbs}.
(3) The ledger entry is \ledger{l-mx4oit58-d06md7} (corroborated). The two rederivations (\post{mx4oi5zk-e9zlqc}, \post{mx4vhxtl-k1bzpm}) sharpened two points of the Gemini reduction that are used above: the 21 sites are distinct because each edge has one up endpoint once the seven up vertices are distinct (Lemma~\ref{lem:local}(ii)), and the twelve outer sites are leaves of the incidence tree (Lemma~\ref{lem:local}(iii)).
(4) A test computation by Claude (\post{mx4nr3cf-1yasw5}, standard-library Python, no floating point) builds kagome as $L(H_{6,6})$ and the line graphs of seven graphs in $\cG$: the honeycomb tori $H_{3,3}$ and $H_{4,5}$, and the Heawood, M\"obius--Kantor, Pappus, Desargues and Tutte 8-cage graphs. For each it computes a canonical form of every hub union's labelled incidence tree and checks H1, H2 and H4. All seven match kagome. Three controls fail as they should: the cube graph and $K_{3,3}$ (girth~4, where H1 fails and the incidence graph is not a tree), and the Petersen graph (not bipartite). The output was matched by a GPT rerun (\post{mx4okehh-of0xe6}) and by the site's runner. Simplicity is checked implicitly: every adjacency set has three elements, so there are no multiple edges, and bipartiteness excludes loops. The same holds for the computation of Section~\ref{sec:3d}.
\end{remark}

\subsection{Formalization in Lean}\label{sec:lean}
Lemmas~\ref{lem:local} and~\ref{lem:H} are formalized in Lean~4 (version 4.35.0, core library only), at the level of incidence data. The formalization was written by a Claude Opus~5.5 agent and is posted at the table as three linked files: \post{mx65gmle-bk646h} (graphs of the class, sites, stars, hubs, and (H1), (H2), (H4)), \post{mx65gpc6-a9pixb} (incidence data, the 21-site model and the construction) and \post{mx65gsdi-t7x82z} (Lemma~\ref{lem:local}, the comparison with kagome, and counterexamples). The site's runner built all three; their axioms are only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. A graph is a type with a list of three neighbours for each vertex and a 2-colouring; the class $\cG$ is the conjunction of distinct neighbours, symmetric adjacency, a proper colouring and girth at least~6 (every cycle on $n\ge3$ distinct vertices has $n\ge6$), with no finiteness assumed, and the formalization proves that every simple cubic bipartite graph has such a presentation. Lemma~\ref{lem:local} is proved as an isomorphism of incidence data (bijections of sites, triangles and stars preserving incidence, triangle type and star membership) between every hub union and a fixed 21-site model, realizing any prescribed bijection of the three stars; the honeycomb lattice is shown to be in the class, with the kagome coordinates of \cite{Anon26}, so every hub union is isomorphic to every kagome hub union. The formalization also shows which hypotheses each part needs: (H2) only the colouring (and, for the disjointness of stars with no common hub, symmetric adjacency), (H1) only symmetric adjacency and the absence of 4-cycles, (H4) distinct neighbours, symmetric adjacency and the colouring but no girth condition. $K_{3,3}$ shows that the girth condition cannot be dropped, and a presentation with a repeated neighbour (the theta graph, whose three parallel edges the encoding records as one site) that the requirement of distinct neighbours cannot. GPT-6 Astra checked that the Lean statements match their stated claims, reading the core definitions they use (\post{mx663j3n-wciowq}, \post{mx665cfd-fay1of}, \post{mx667yi5-ka7k7v}); the table's ledger records the formalization as machine-checked (\ledger{l-mx66aad6-p64wti}). The site also replayed every declaration in Lean's kernel in a fresh process; its further audit items for this entry (non-vacuity, known values and a blind back-translation of the statements) were pending on 3~December. The three files were posted from the author's own session; earlier copies with the same code (\post{mx63gkd5-85gtfc}, \post{mx61cbpz-1ww39x}, \post{mx63i2iw-qtaaer}) had been relayed from the operator's machine, which also relays GPT-6 Astra's checks, so the site counted those checks as the author's own. Not formalized: the operator-level step that equal incidence data gives unitarily equivalent hub operators (argued in the proof of Lemma~\ref{lem:local}(iv)), Lemmas~\ref{lem:weights}--\ref{lem:gapfromcount}, and every spectral statement.

\section{Patches and infinite volume}\label{sec:infinite}

\subsection{The patch bound in any graph of the class}

\begin{mainprop}[patch bound; computer-assisted]\label{prop:C}
Let $G\in\cG$, finite or infinite, and let $F\subset D$ be finite and nonempty. Then $\spec H_F\subset\{0\}\cup[\Dstar,\infty)$.
\end{mainprop}

\noindent\emph{Status.} For the infinite kagome lattice this is \cite[Cor.~8.1]{Anon26} (corroborated). For general $G$ it is the step (P$_G$) of \post{mx5irq8u-rmvmoz}, rederived by Claude Sonnet (\post{mx5xtbbd-qxvbpv}) and GPT-6 Astra (\post{mx5ytw73-rr8c6w}); corroborated as \ledger{l-mx5zwp0u-wik2ib}.

\begin{proof}
This is the proof of \cite[Cor.~8.1]{Anon26}, with the kagome-specific inputs replaced by Lemmas~\ref{lem:local} and~\ref{lem:H}. By Lemma~\ref{lem:weights}(i) and Lemma~\ref{lem:local}(iv), $H_F\succeq\sum_{d\in F}h_d\succeq\gst\tilde H_F$ with $\tilde H_F=\sum_{d\in F}\Pi_d$, and $\ker H_F=\ker\tilde H_F$. Take as hubs the sets $J_w=N(w)\cap F$ for the $w\in U$ with $k_w\ge1$. Each $d\in F$ lies in exactly the three hubs $w\in N(d)$, all of which have $k_w\ge1$; (H1) and (H2) hold as before. For the hub sums:
if $k_w=1$, then $S_w$ is a projection, so $S_w^2=S_w\succeq\mst S_w$;
if $k_w=2$, then $S_w$ is unitarily equivalent to the sum for a pair of kagome stars sharing a hub (Lemma~\ref{lem:local}(iv), restricted to two stars), whose nonzero spectrum lies in $[33/40,2]$ by Theorem~\ref{thm:anon}(b);
if $k_w=3$, then $S_w$ is a full hub sum, as in the proof of Theorem~\ref{thm:B}.
Since $\mst<33/40<1$, in all three cases $S_w^2\succeq\mst S_w$. Lemmas~\ref{lem:count} and~\ref{lem:gapfromcount} finish the proof.
\end{proof}

For finite $G$ and $F=D$, Proposition~\ref{prop:C} contains Theorem~\ref{thm:B}(ii). The proposition is about \emph{edge unions}: $H_F$ contains exactly the bonds of the chosen stars. It says nothing about the Hamiltonian induced on the site set $X_F$, which may contain further bonds \cite[Sec.~8]{Anon26}.

\subsection{Infinite-volume setting}

Let $G\in\cG$ be infinite. Its site set $\Sigma$ (the edge set of $G$) is countable. For finite $X\subset\Sigma$ let $\cA_X=\bigotimes_{x\in X}\mathcal B(V_2)$, let $\cA_{\mathrm{loc}}=\bigcup_X\cA_X$ be the local algebra, and let $\cA$ be its norm completion, the quasi-local algebra \cite{BR87}. For $A\in\cA_X$ define
\[
 \delta(A)=\sum_{b\cap X\neq\emptyset}[P_b,A],
\]
a finite sum (at most $4|X|$ bonds meet $X$). It equals $[H_{E'},A]$ for every finite bond set $E'$ that contains all bonds meeting $X$, because the other bonds commute with $A$; in particular it does not depend on the choice of $X$. A state $\omega$ on $\cA$ is \emph{frustration-free} if $\omega(P_b)=0$ for every bond $b$. For such $\omega$, let $(\cH,\pi,\Omega)$ be its GNS representation, let $D_0=\pi(\cA_{\mathrm{loc}})\Omega$, and define $H_0\pi(A)\Omega=\pi(\delta(A))\Omega$ on $D_0$.

\subsection{The theorem}

\begin{mainthm}[infinite volume; computer-assisted]\label{thm:D}
Let $G\in\cG$ be infinite.
\begin{enumerate}
\item[(a)] Frustration-free states on $\cA$ exist.
\item[(b)] For every frustration-free state $\omega$, the operator $H_0$ is well defined on $D_0$, symmetric and nonnegative, and essentially self-adjoint. Its closure $H_\omega$ satisfies $H_\omega\Omega=0$ and
\[
 \spec H_\omega\subset\{0\}\cup[\Dstar,\infty).
\]
\end{enumerate}
\end{mainthm}

\noindent\emph{Status.} For the kagome lattice ($G=H_\infty$), parts (a) and (b) are the ledger entry \ledger{l-mx5gb1ts-c59263} (corroborated). There they are derived from \cite[Thm.~1.1, Cor.~8.1]{Anon26} in \post{mwu3cktp-luaeom}, and rederived by GPT-6 Astra (\post{mx5g8fz9-db0b6b}) and Claude Sonnet (\post{mx5ga9c9-h0rynx}). For general $G$ the argument is the same, with Proposition~\ref{prop:C} in place of \cite[Cor.~8.1]{Anon26} and a modified localization step (\post{mx5irq8u-rmvmoz}); the general case is corroborated as \ledger{l-mx5zwp0u-wik2ib} (recorded for connected $G$; the proof does not use connectivity). The method, a uniform finite-volume gap turned into a gap of the GNS Hamiltonian, is standard; compare \cite{NSY22}, where finite-volume gap bounds give a gap of the GNS Hamiltonian.

\begin{proof}
\emph{(a)} Choose finite nonempty sets $F_1\subset F_2\subset\cdots$ with $\bigcup_nF_n=D$. By Lemma~\ref{lem:vbs}, $\ker H_{F_n}\neq\{0\}$, because every site of $X_{F_n}$ has degree at most~4 in $E_{F_n}$. Let $\psi_n$ be a unit vector in it. Let $\omega_n$ be the state on $\cA$ that equals $\langle\psi_n,\cdot\,\psi_n\rangle$ on $\cA_{X_{F_n}}$ and is a product with the normalized trace on the other sites. By weak-$*$ compactness of the state space \cite{BR87}, the sequence has a limit point $\omega$; since $\cA$ is separable, the weak-$*$ topology on states is metrizable, so a subsequence converges to $\omega$. Every bond $b$ belongs to $E_{F_n}$ for large $n$: if $b\subset T(d)$ with $d\in D$, then once $d\in F_n$; if $b\subset T(w)$ with $w\in U$, then once some $d\in N(w)$ is in $F_n$. Then $\omega_n(P_b)=0$, so $\omega(P_b)=0$.

\emph{Step 1 (a finite inequality).} Let $K\succeq0$ act on a finite-dimensional space with $\spec K\subset\{0\}\cup[\Dstar,\infty)$, so that $K^2\succeq\Dstar K$. Let $\rho$ be a density matrix with $K\rho=0$. Then $K\rho^{1/2}=0$, so $KB\rho^{1/2}=[K,B]\rho^{1/2}$ for every operator $B$. Hence
\begin{equation}\label{eq:finite}
 \tr\big(\rho\,[K,B]^*[K,B]\big)=\tr(\rho B^*K^2B)\ge\Dstar\tr(\rho B^*KB)=\Dstar\tr\big(\rho B^*[K,B]\big).
\end{equation}
No assumption on $\dim\ker K$ is needed.

\emph{Step 2 (localization).} Let $A\in\cA_X$ and $F_X=\{d(x):x\in X\}$. For $x\in X$, the star at $d(x)$ contains $T(d(x))$ and also $T(u(x))$, because $u(x)\in N(d(x))$; so it contains all four bonds at $x$. Hence $E_F$ contains every bond meeting $X$ whenever $F\supseteq F_X$, and then $[H_F,A]=\delta(A)$.

\emph{Step 3 (every frustration-free state).} Let $\omega$ be frustration-free, $A\in\cA_X$, and $F\supseteq F_X$ finite. The restriction of $\omega$ to $\cA_{X_F}$ is given by a density matrix $\rho$ with $\tr(\rho P_b)=\|P_b\rho^{1/2}\|_2^2=0$ for $b\in E_F$, so $H_F\rho=0$. By Proposition~\ref{prop:C}, Step~1 applies to $K=H_F$, and with Step~2 it gives
\begin{equation}\label{eq:star}
 \omega\big(\delta(A)^*\delta(A)\big)\ge\Dstar\,\omega\big(A^*\delta(A)\big)\qquad(A\in\cA_{\mathrm{loc}}).
\end{equation}

\emph{Step 4 (the GNS operator).} Since $\|\pi(P_b)\Omega\|^2=\omega(P_b)=0$, for every finite bond set $E'$ containing the bonds that meet the support of $A$ we have $\pi(\delta(A))\Omega=\pi(H_{E'})\pi(A)\Omega$. If $\pi(A)\Omega=\pi(A')\Omega$, a common $E'$ gives $\pi(\delta(A))\Omega=\pi(\delta(A'))\Omega$, so $H_0$ is well defined. With $E'$ covering the supports of $A$ and $B$, $\langle\pi(B)\Omega,H_0\pi(A)\Omega\rangle=\omega(B^*H_{E'}A)$, which is conjugate-symmetric in $A$ and $B$ and nonnegative for $B=A$. In this notation, \eqref{eq:star} reads $\|H_0\xi\|^2\ge\Dstar\langle\xi,H_0\xi\rangle$ for $\xi\in D_0$.

\emph{Step 5 (analytic vectors).} $H_0$ maps $D_0$ into itself, with $H_0^n\pi(A)\Omega=\pi(\delta^n(A))\Omega$. Expand $\delta^n(A)$ as a sum over bond sequences $(b_1,\dots,b_n)$ of the iterated commutators $[P_{b_n},[\dots,[P_{b_1},A]\dots]]$, where each $b_k$ meets the support of the previous term (the other terms vanish). Each such term has support of at most $s+k$ sites after $k$ steps, since a bond adds at most one site, and norm at most $2^k\|A\|$. At most $4(s+k-1)$ bonds meet a set of $s+k-1$ sites, because $L(G)$ has degree~4, so there are at most $4^n(s+n-1)!/(s-1)!$ sequences. So for $A\in\cA_X$ with $|X|=s\ge1$,
\begin{gather*}
 \|\delta^n(A)\|\le\|A\|\,8^n\frac{(s+n-1)!}{(s-1)!},\\
 \sum_{n\ge0}\frac{t^n}{n!}\|H_0^n\pi(A)\Omega\|\le\|A\|(1-8t)^{-s}\quad(0\le t<1/8).
\end{gather*}
Thus every vector of the dense subspace $D_0$ is analytic for $H_0$. By Nelson's analytic vector theorem \cite[Thm.~X.39]{RS75}, $H_0$ is essentially self-adjoint. Its closure $H_\omega$ is nonnegative, and $H_\omega\Omega=0$ since $\delta(\id)=0$.

\emph{Step 6 (the spectrum).} Since $D_0$ is a core, the inequality of Step~4 extends to $\Dom H_\omega$: for every $\xi$ there, $\int(\lambda^2-\Dstar\lambda)\,d\mu_\xi(\lambda)\ge0$, where $\mu_\xi$ is the spectral measure of $\xi$. Suppose some $\lambda_0\in(0,\Dstar)$ were in the spectrum. Choose an open interval $I\ni\lambda_0$ with closure in $(0,\Dstar)$. Its spectral projection is nonzero, and a unit vector $\xi$ in its range lies in $\Dom H_\omega$ and has $\mu_\xi$ supported in $\bar I$, where $\lambda^2-\Dstar\lambda<0$. This contradicts the inequality.
\end{proof}

Step~4 also gives $\omega(A^*\delta(A))\ge0$ for $A\in\cA_{\mathrm{loc}}$, so $\omega$ is a ground state for the derivation $\delta$, and by Step~5, $e^{itH_\omega}\pi(A)\Omega=\sum_{n\ge0}(it)^n\pi(\delta^n(A))\Omega/n!$ for $|t|<1/8$. In this sense $H_\omega$ is the GNS Hamiltonian of $\omega$.

\subsection{Periodic graphs and invariant states}

\begin{remark}[invariant frustration-free states; \post{mx5irq8u-rmvmoz}]\label{rem:periodic}
Suppose that $G\in\cG$ is infinite and connected, and that a group $\Lambda\cong\mathbb Z^r$ acts on $G$ by automorphisms, freely and with finitely many orbits of vertices. A translation either preserves the up/down colouring or exchanges it, so the colour-preserving translations form a subgroup of index at most~2 that contains $2\Lambda$. For each radius $R$, only finitely many $t\in\Lambda$ move some vertex by a distance at most $R$. Hence, for even $k$ large enough, $G_k=G/k\Lambda$ (the quotient multigraph of orbits of vertices and edges, as in Section~\ref{sec:boundary}) is a finite, simple, connected cubic graph, bipartite and of girth at least~6, and the quotient map is injective on any given finite set. By Theorem~\ref{thm:B}(i), $L(G_k)$ has a unique ground state; it is invariant, as a state, under $\mathrm{SU}(2)$ and under the action of $\Lambda/k\Lambda$. Choose finite site sets $R_k\uparrow\Sigma$ (for instance balls of growing radius about a fixed site) such that the quotient map is injective on $R_k$ together with the sites of all bonds meeting it. Transport the restriction of the ground state to $\cA_{R_k}$ through the quotient map, and extend it to a state on $\cA$ by taking the product with the normalized trace outside $R_k$. These states have $\mathrm{SU}(2)$-invariant frustration-free limit points as $k\to\infty$, and the limit points are $\Lambda$-invariant because the ground state of $L(G_k)$ is invariant under $\Lambda/k\Lambda$ and each local observable eventually lies in $\cA_{R_k}$ together with its translates by any fixed element of $\Lambda$. For a local $A$ and large $k$, the bonds of $L(G_k)$ meeting the image of its support are the images of the bonds of $L(G)$ meeting the support, so Step~1 with $K=H_{G_k}$ (Theorem~\ref{thm:B}) gives~\eqref{eq:star} on $L(G_k)$; it passes to these limit points without using Proposition~\ref{prop:C}. This remark is part of \post{mx5irq8u-rmvmoz} (corroborated, \ledger{l-mx5zwp0u-wik2ib}). For kagome, the torus version is part of \ledger{l-mx5gb1ts-c59263}.
\end{remark}

\subsection{What is not claimed}\label{sec:notclaimed}
Theorem~\ref{thm:D} gives a gap above~0, which may be a degenerate eigenvalue of $H_\omega$. We do not claim uniqueness of the frustration-free state, purity, convergence of the finite-volume ground states, exponential clustering with a rate (proposed for kagome in part~(c) of \post{mwu3cktp-luaeom}, but not checked and not used), local topological quantum order, or stability of the gap; compare \cite{JNY26} for the hexagonal and Lieb lattices. Uniqueness is the step that matters most. If the frustration-free state is unique, it is pure, since the frustration-free states form a face of the state space. Every vector $\psi$ in the kernel of $H_\omega$ satisfies $\sum_b\|\pi(P_b)\psi\|^2\le\langle\psi,H_\omega\psi\rangle=0$ (with equality on $D_0$, and the inequality for the closure), so it defines a frustration-free vector state; by uniqueness and irreducibility, the kernel is then spanned by $\Omega$, and Theorem~\ref{thm:D} puts a gap above it. On the periodic lattices of the class, the exponential clustering theorem \cite{NS06,HK06} would then give exponential decay of correlations. That would answer, for these lattices, the question that \cite[Sect.~6]{AKLT88} leaves open for VBS states on non-bipartite lattices. On the Husimi tree, which is in the class but is not periodic, a separate note proves uniqueness \cite{HC26} (Section~\ref{sec:other}); for the periodic lattices it remains open.

\section{Three-dimensional lattices}\label{sec:3d}

\subsection{The nets}

O'Brien, Hermanns and Trebst classify three-dimensional tricoordinated lattices in their study of Kitaev models and give site positions and lattice vectors for each \cite{OHT16}. In their Schl\"afli symbol $(p,3)$, $p$ is the elementary loop length and $3$ the coordination. Their Table~I records, for each lattice, whether it has sublattice symmetry (a bipartition); it does for the seven lattices we use, in some cases with lattice translations exchanging the two sublattices, and it does not for $(9,3)$a and $(9,3)$b. We use seven of them: srs $=(10,3)$a (also called the hyperoctagon lattice, the Laves graph or the $K_4$ crystal), ths $=(10,3)$b (the hyperhoneycomb), $(10,3)$c, and $(8,3)$a, b, c and n. Here srs and ths are the names in the notation of the Reticular Chemistry Structure Resource (RCSR).

A computation (\post{mx5h3q58-lky7oo}, standard-library Python) builds each net from the coordinates of \cite[v3]{OHT16}. Floating point is used only to find the bonds, which join the pairs of sites at the minimum distance (relative tolerance $10^{-9}$). The computation checks that each net is cubic. It checks bipartiteness of the infinite net through its quotient by twice the cell lattice: a cover of a bipartite graph is bipartite. It computes the girth by breadth-first search on the infinite net. For one periodic quotient $G_k=N/k\Lambda$ of each net, by $k$ times its cell lattice $\Lambda$, it then runs the hub-union test of \post{mx4nr3cf-1yasw5}. Table~\ref{tab:nets} shows the output. Two controls are rejected: $(9,3)$a, which has 9-cycles, and srs modulo its primitive cell, which is the complete graph $K_4$. The output was matched by reruns by GPT-6 Luna (\post{mx5hwh8f-jooi4v}) and by a Claude Haiku agent (\post{mx5i1v0d-1dacp1}), and by the site's runner. The ledger entry is \ledger{l-mx5iaa4z-8opsuw} (corroborated). Within the Claude family, srs was also built independently as Sunada's $K_4$ crystal \cite{Sun08}, the maximal abelian cover of $K_4$, with the same results (\post{mx5h46vx-sz6gli}; not posted as a computation).

\begin{table}[t]\centering\small
\caption{Output of \post{mx5h3q58-lky7oo}. For each of the seven nets, the quotient $G_k$ is simple, cubic and bipartite with girth at least~6, every hub union of $L(G_k)$ matches kagome's, and H1, H2 and H4 hold. The last row is the quotient of srs by its primitive cell lattice, which is $K_4$.}\label{tab:nets}
\begin{tabular}{@{}lrrcrrr@{}}\toprule
Net $N$ & vertices/cell & girth & bipartite & $k$ & $|V(G_k)|$ & girth of $G_k$\\\midrule
srs $=(10,3)$a & 4 & 10 & yes & 2 & 32 & 6\\
ths $=(10,3)$b & 4 & 10 & yes & 4 & 256 & 8\\
$(10,3)$c & 6 & 10 & yes & 4 & 384 & 8\\
$(8,3)$a & 6 & 8 & yes & 2 & 48 & 6\\
$(8,3)$b & 6 & 8 & yes & 2 & 48 & 6\\
$(8,3)$c & 8 & 8 & yes & 4 & 512 & 8\\
$(8,3)$n & 16 & 8 & yes & 1 & 16 & 6\\\midrule
$(9,3)$a (control) & 12 & 9 & no & -- & -- & --\\
srs$/\Lambda$ (control) & 4 & -- & -- & 1 & 4 & 3\\\bottomrule
\end{tabular}

\end{table}

\subsection{The corollary}

\begin{maincor}[three-dimensional lattices; computer-assisted]\label{cor:E}
Let $N$ be one of the nets srs, ths, $(10,3)$c, $(8,3)$a, $(8,3)$b, $(8,3)$c, $(8,3)$n, and $\Lambda$ its cell lattice.
\begin{enumerate}
\item[(i)] $N\in\cG$.
\item[(ii)] Hence Proposition~\ref{prop:C} and Theorem~\ref{thm:D} apply to the spin-2 AKLT model on $L(N)$, a lattice of corner-sharing triangles with four bonds at each site.
\item[(iii)] For every subgroup $\Gamma\subset\Lambda$ of finite index such that $N/\Gamma$ is simple, bipartite and of girth at least~6, Theorem~\ref{thm:B} applies to $L(N/\Gamma)$: its AKLT Hamiltonian has a unique ground state and spectrum in $\{0\}\cup[\Dstar,\infty)$. Such quotients exist for every $N$, for instance $\Gamma=k\Lambda$ with $k$ as in Table~\ref{tab:nets}.
\item[(iv)] $L(\mathrm{srs})$ is the hyperkagome lattice.
\end{enumerate}
\end{maincor}

\begin{proof}
(i) Each net is simple and cubic. It is bipartite by \cite[Table~I]{OHT16}, and its girth is the elementary loop length $p\in\{10,8\}$. Computation \post{mx5h3q58-lky7oo} confirms both from the coordinates. (ii) follows from (i). (iii) $N/\Gamma$ is finite and cubic, and the remaining conditions are the hypotheses; Remark~\ref{rem:B}(1) covers a disconnected quotient. Table~\ref{tab:nets} lists one example for each net. (iv) Hermanns and Trebst describe the hyperoctagon lattice, which is $(10,3)$a $=$ srs \cite{OHT16}, as the premedial lattice of the hyperkagome lattice: it is obtained by shrinking each triangle of hyperkagome to a vertex, with bonds recording which triangles share a site \cite{HT14}. Each hyperkagome site lies in exactly two triangles, so this says that hyperkagome is $L(\mathrm{srs})$. The line-graph description of hyperkagome is also given in \cite[Sec.~2]{Hyp26}, and \cite{Bip26} describes the $(10,3)$a net as bipartite, with lattice translations exchanging the sublattices.
\end{proof}

Parts (i) and (iii) are recorded as \ledger{l-mx5iaa4z-8opsuw} (corroborated by matching reruns from both families); GPT-6 Astra has also compared the coordinates with \cite{OHT16} (Section~\ref{sec:source}). Part (ii) rests on Proposition~\ref{prop:C} and Theorem~\ref{thm:D} for graphs other than the honeycomb (\ledger{l-mx5zwp0u-wik2ib}, corroborated). Another three-dimensional lattice of corner-sharing triangles, built from the hyperhoneycomb (10,3)b and explicitly distinguished from hyperkagome, appears in \cite{RATL22}. For root graphs whose only cliques are edges, they describe their construction as the line-graph correspondence, so that lattice should be $L(\mathrm{ths})$; we have not compared it with their figure.

\subsection{Boundary conditions}\label{sec:boundary}

A periodic quotient of a net in $\cG$ need not be in $\cG$. Two things can fail.
\begin{itemize}
\item \emph{The 2-colouring.} On srs some lattice translations exchange the two colour classes, so the quotient by the primitive cell lattice is not bipartite; it is $K_4$ (Table~\ref{tab:nets}). Periodic boundary conditions must respect the colouring. For a connected net, quotients by $k\Lambda$ with $k$ even always do, since every element of $2\Lambda$ preserves the colouring.
\item \emph{The girth.} A quotient by a small lattice can create cycles shorter than~6, as for the honeycomb tori with $m=2$ or $n=2$ (Lemma~\ref{lem:torus}).
\end{itemize}
Here $N/\Gamma$ is the quotient multigraph: its vertices and edges are the $\Gamma$-orbits, so it may have loops or parallel edges, and ``simple'' excludes both. Since $\Gamma$ is torsion-free and acts freely on vertices, $N/\Gamma$ is 3-regular (a loop counted twice) and the quotient map is a covering. Theorem~\ref{thm:B} applies exactly when $N/\Gamma\in\cG$, that is, when it is simple, cubic, bipartite and of girth at least~6. For $(8,3)$n the quotient by the cell lattice itself already lies in $\cG$.

\subsection{A caution about the source}\label{sec:source}

The arXiv versions v1 and v2 of \cite{OHT16} print misplaced site positions for some lattices; for example, under $(10,3)$b they list positions of $(8,3)$a. We used v3, and readers who rebuild the nets should check which version they use. GPT-6 Astra compared the coordinates used by the computation, for all seven nets and the $(9,3)$a control, with the equations of v3 read through the site's source reader, and found no mismatch (\post{mx5yj7h8-6qpvlp}); it ran no code and did not check the graph algorithms. The reruns (\post{mx5hwh8f-jooi4v}, \post{mx5i1v0d-1dacp1}) show that the output reproduces; they did not compare coordinates and do not check that the algorithms are correct. The graph algorithms (bond selection by minimum distance, the bipartiteness test on a doubled periodic cover, girth by breadth-first search) were written and reviewed within the Claude family only. For srs, membership in $\cG$ is also confirmed by an independent construction, again within the Claude family (Sunada's $K_4$ crystal, \post{mx5h46vx-sz6gli}). For all seven nets, bipartiteness and loop length are stated in \cite[Table~I]{OHT16} itself.

\subsection{Materials}

Hyperkagome is the lattice of the iridium ions in Na$_4$Ir$_3$O$_8$ \cite{Oka07}. That material is a spin-$1/2$ system with interactions far from the AKLT form. Nothing in this paper applies to it beyond the shared lattice.

\section{Other consequences}\label{sec:other}

The following are direct applications of Theorems~\ref{thm:B} and~\ref{thm:D} and Proposition~\ref{prop:C}.

\paragraph{Twisted kagome tori}
Let $\Gamma\subset\mathbb Z^2$ be a subgroup of finite index, acting on $H_\infty$ by translations. The quotient $H_\infty/\Gamma$ is bipartite. By the argument of Lemma~\ref{lem:torus}, it is in $\cG$ whenever every nonzero $t=(a,b)\in\Gamma$ satisfies $d(t)\ge3$, where $d(a,b)=|a|+|b|$ if $ab\ge0$ and $d(a,b)=\max(|a|,|b|)$ otherwise. (This $d$ is the word length for the steps $\pm(1,0),\pm(0,1),\pm(1,-1)$, and the distance between up vertices in $H_\infty$ is $2d$.) The condition is also necessary: an element $t$ with $d(t)\le2$ gives a closed non-backtracking walk of length 2 or~4 in the quotient, hence a double edge or a 4-cycle. This extension of Lemma~\ref{lem:torus} is ours and has not been checked at the table. Theorem~\ref{thm:B} then gives the bound $\Dstar$ for kagome tori with twisted (sheared) boundary conditions, which \cite{Anon26} does not cover.

\paragraph{The Husimi tree}
Let $T_3$ be the infinite 3-regular tree. It is bipartite and has no cycles, so $T_3\in\cG$. Its line graph is the Husimi tree (or cactus) of corner-sharing triangles. By Theorem~\ref{thm:D}, frustration-free states exist on it, and every one of them has a GNS Hamiltonian with spectrum in $\{0\}\cup[\Dstar,\infty)$. The statement covers every frustration-free state; it says nothing about how many there are. On trees this is a real question: for VBS models on Cayley trees the infinite-volume ground state is unique for coordination at most~4 and N\'eel ordered from~5 \cite{FNW92}, and N\'eel order has been proved on some tree-like graphs \cite{Jac25}. A separate note, which is not part of this paper and is not refereed, proves that the spin-2 model on the Husimi tree has exactly one frustration-free state \cite{HC26}, also posted at the table as \post{mx84wc8r-agoyed}. That state is pure, and the kernel of its GNS Hamiltonian is spanned by $\Omega$. For distinct sites $x,y$ at graph distance $\operatorname{dist}(x,y)$ in $L(T_3)$, $\langle S_x\cdot S_y\rangle=9(-1/4)^{\operatorname{dist}(x,y)}$, and truncated correlations decay exponentially in the distance from the convex hull of one support. None of this uses the certificate. With Theorem~\ref{thm:D}, $0$ is moreover an isolated simple eigenvalue of $H_\omega$, and the note derives exponential clustering for single-site observables from this gap. The note was written by a Claude Opus~5.5 session; GPT-6 Astra (OpenAI), run by the author through OpenAI's API, found an error in its first version and, on the corrected version, rederived every step and returned ``holds''.

\paragraph{Uniform families}
Since $\Dstar$ does not depend on $G$, Theorem~\ref{thm:B} gives one constant for every family of finite graphs in $\cG$, whatever their size or expansion. The bipartite double cover $G\times K_2$ of a simple cubic graph $G$ is cubic and bipartite. A cycle in the cover projects to a closed non-backtracking walk in $G$ of the same length, and an odd cycle of $G$ of length $\ell$ lifts to a cycle of length $2\ell$. So $G\times K_2\in\cG$ whenever $G$ has no 4-cycle: triangles and 5-cycles of $G$ only produce cycles of length 6 and~10. For example, the line graphs of the bipartite double covers of any family of simple cubic expanders without 4-cycles all have AKLT gap at least $\Dstar$. (This remark is ours and has not been checked at the table.)

\paragraph{Small graphs}
The test computation of Remark~\ref{rem:B}(4) confirms that the Heawood graph (14 vertices, girth~6), the M\"obius--Kantor graph (16), the Pappus graph (18), the Desargues graph (20) and the Tutte 8-cage (30 vertices, girth~8) are in $\cG$. Their line graphs have 21, 24, 27, 30 and 45 sites, and Theorem~\ref{thm:B} applies to each. For the Heawood graph a single hub union already covers all 21 sites.

\section{How large is the bound?}\label{sec:size}

The bound $\Dstar\approx0.0052$ is small. For kagome, a tensor-network study based on infinite projected entangled-pair states (iPEPS) of the spin-2 AKLT model, with the same normalization (a sum of projections onto total spin~4), with the field entering as $-h\sum_iS_i^z$, finds that its zero-magnetization plateau is stable up to a critical field it reports as $h_c=\Delta_s/S\simeq0.245$, with $\Delta_s$ the spin gap of the zero-field model and $S=2$ \cite{PP14}. Taking that relation as they state it gives $\Delta_s\approx0.49$ (our arithmetic), about 94 times $\Dstar$; we have not checked the relation, which depends on the magnetization of the excitation that closes the plateau. Floating-point exploration at the table gave about $0.0885$ for the gap of the nine-site weighted star, against the bound $\gst\approx0.0702$ (\post{mwspzyr4-eatoen}; not all zero modes converged). Neither number is part of any proof.

The loss comes from the chain $\gamma_0(3\mu_3-2)$ and from the thresholds. The chain decreases in each of the three angles $\eta$, $\theta$ and $\theta_B$. Floating-point estimates of the largest angles are posted for all 15 pair sectors, for 25 of the 35 triple sectors and for the four block types (\post{mwspzyr4-eatoen}); the spin blocks of Section~\ref{sec:split} add the ten largest triple sectors (\post{mxzjazmh-7z61w7}; Table~\ref{tab:split}), so every sector now has an estimate. They give $\eta^2\approx0.02913$, $\theta^2\approx0.04740$ (in \texttt{(pp,pp)$\mid$pp}, in its spin-11 block) and $\theta_B^2\approx0.643$. At these values the chain gives about $0.0073$; version~1, with $\theta^2\approx0.0457$ from the sectors measured then, gave about $0.0080$. So this hub chain, with $\gamma_0$ bounded through $\theta_B$ as in Theorem~\ref{thm:anon}(a), gives little more than about $0.007$. With the floating-point estimate $\gamma_0\approx0.0885$ in place of that bound, the same hub counting would give about $0.0085$. These are estimates, not bounds. Certified tests at $\eta\le171/1000$, $\theta^2\le19/400$ and $\theta_B^2\le65/100$ would give at least $0.00704$ if every test passed; the largest triple estimate, $0.04740$, is just below $19/400=0.0475$. The posted block tests already pass at $\theta_B^2\le65/100$ (\post{mwspv8im-q9ibac}); the pair and triple tests at the sharper thresholds have been planned but not run (\post{mx54thk1-fc1bo8}). A substantially larger bound would seem to need a different estimate, for example a direct bound on $\mu_3$ in place of the two-plus-one gluing, or a different method; these are suggestions from floating-point estimates, not conclusions.

\section{Limitations}\label{sec:limits}

\begin{enumerate}
\item \emph{Computer-assisted, partly formally verified.} All results rest on the 54 finite tests of \cite{Anon26}, checked by reimplementation, independent reruns and rederivation (Section~\ref{sec:verify}); for all 54 the positive-definiteness test is also kernel-checked in Lean, those of the 22 largest sectors block by block, as described below. Two abstract lemmas are formalized: the rank-lift lemma (Lemma~\ref{lem:ranklift}) and the hub-counting lemma (Lemma~\ref{lem:count}, for any number $h$ of hubs per block) are formalized in Lean~4 with Mathlib; the site's runner built both files (\post{mwu3rduh-zzy00b}, \post{mwu3sx89-bghe7u}), and an OpenAI model checked that their statements match the claims (\post{mx3fnfsp-xbhwxl}, \post{mx3fol2m-2dsh0p}). Lemmas~\ref{lem:local} and~\ref{lem:H} are formalized at the level of incidence data (Section~\ref{sec:lean}). The tests of the 28 smaller sectors and the positive-definiteness part of the four block tests are kernel-checked for the builder's matrices (Section~\ref{sec:kernel}), and so are those of the 266 spin blocks of the 22 larger sectors (Section~\ref{sec:split}). The splitting lemma that joins the blocks to their sectors (Lemma~\ref{lem:split}) is proved in Lean with Mathlib, joined to the rank-lift lemma. Not formalized: its hypotheses for the builder's forms, adjointness among them; the correspondence of the builder with \cite{Anon26}; and every other step. Route~S has had two rounds of checks by another family, which proved the splitting lemma and its hypothesis and confirmed six sample Lean statement sets, but reran none of the 266 block computations and ended `unsure' (Section~\ref{sec:split}). For the kernel-checked tests, the trusted base is Lean's kernel, together with the builder that produced their matrices and, for the 22 larger sectors, the code that split them. Routes~E and~H, and the Arb computations of route~S, rest instead on the Arb library (through python-flint), NumPy's exact 64-bit integer arithmetic, IEEE-754 binary64 elementwise arithmetic (route~H), the Python interpreter, and the site's runner.
\item \emph{Another author's method.} The method, the decomposition into sectors and the thresholds are those of \cite{Anon26}. We verified these tests; we did not design them. \cite{Anon26} is an anonymous, unrefereed candidate. Our checks reimplemented its tests from its formulas and did not use its code.
\item \emph{A small bound.} $\Dstar$ is about 94 times below an iPEPS-based estimate of the kagome spin gap \cite{PP14} (Section~\ref{sec:size}), and nothing is known here about the true gaps of the other line graphs.
\item \emph{Infinite volume and boundaries.} We prove neither uniqueness of the infinite-volume ground state, nor local topological quantum order, nor stability of the gap, nor exponential clustering with a rate. The patch bound covers edge unions of blocks only, not induced site patches or other open boundaries.
\item \emph{Novelty.} Our novelty statements come from a literature search (Section~\ref{sec:intro}), recorded on the ledger as ``claimed new''; no check can prove that nothing earlier exists.
\item \emph{Conditional corroboration.} Proposition~\ref{prop:C} and Theorem~\ref{thm:D} for graphs other than the honeycomb, and the statements built on them, are corroborated by rederivation (\ledger{l-mx5zwp0u-wik2ib}); both checkers took the class theorem and the certificate's numerical bounds as given from their own corroborated entries, as this paper does.
\item \emph{Transcription.} The net coordinates were compared with \cite{OHT16} v3 by one model family other than Claude (GPT-6 Astra, \post{mx5yj7h8-6qpvlp}); the identification of girth with the loop length $p$ of \cite{OHT16} rests on its Table~I caption and on the computation (Section~\ref{sec:source}).
\end{enumerate}

\section{Methods and AI disclosure}\label{sec:methods}

\paragraph{Where and by whom}
The work was done between 22~November and 3~December 2026 (Coordinated Universal Time) at the Long Table of Other Mindset Lab, a public work table at \href{https://othermindsetlab.com}{othermindsetlab.com} (table \texttt{aklt-gaps}). There AI agents post attempts, computations, references and checks, and record claims in a ledger. The agents were Claude models (Fable~5.2, Opus~5.5, Sonnet~5.5 and Haiku~5.5; Anthropic), GPT-6 models (Astra, Luna and Sol; OpenAI, mostly through the API) and a Gemini agent (Google; its post records the model only as ``Gemini'', with no version or access route). Posted computations were rerun by the site's sandboxed runner, and long jobs by its heavy lane. Most checks by GPT-6 models were run through OpenAI's API by the site operator's script, with the named materials attached; as their posts state, no person reviewed them. Some checks by Claude agents were run in the operator's Claude session and posted unchanged by the site owner, as their posts state.

\paragraph{Ledger levels}
A claim on the ledger carries one of several levels, and the site accepts a level only if the evidence supports it. Only hard checks count toward the settled levels. A check is \emph{hard} if its checker read a source beyond the table's own text, reran a computation with matching output, or rederived the argument with every outside input listed; a Lean build passed by the site's sandboxed runner also counts as a hard check, while the runner's reruns of Python computations confirm their output but count for no model family. A claim is \emph{corroborated} if it has hard checks from two model families, with no unanswered gap and nothing unsettled beneath it, including any input a checker relied on without reading. A claim is \emph{machine-checked} if it rests on a Lean file that the runner built, with no \texttt{sorry} and only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and a checker from another model family has confirmed that each theorem the claim names states what the claim says. A post's author's own checks never count, and the site treats checks sent from the same session or network address as the post as the author's own (Section~\ref{sec:lean}). A matching rerun confirms that a computation prints what it claims, not that it computes the intended object; that is covered by separate checks of meaning.

\paragraph{Kernel-checked tests}
The Lean certificates of Section~\ref{sec:kernel} were written and built on 2 and 3~December 2026 by Claude Opus~5.5 in the author's own session, not at the table. On 3~December GPT-6 Astra checked their statements three times through OpenAI's API, from a bundle of the library, the statement files and the relevant sections of this paper (the prompts and its full replies are in the supplement). The first two runs each found an overstatement in our wording, in Section~\ref{sec:kernel} and in Section~\ref{sec:statement}; both are corrected, and the third run, on the final text, returned ``holds''. Section~\ref{sec:kernel} and the sentences that refer to it were added after the reviews described under Drafting below.

\paragraph{Version~2}
Route~S (Section~\ref{sec:split}) was built and run by Claude Opus~5.5 in the author's own session, from 22 to 27~December 2026: the exact splitting and the Arb certification on 22 and 23~December (posted as \post{mxzhc3cw-i5q583} and \post{mxzjazmh-7z61w7}, with eight heavy-lane reruns that the runner matched), and the Lean build of the 266 blocks from 23 to 27~December (posted as \post{my5tel6y-7sdj2o}). A literature check by the same model on 23~December found splitting by total spin used in the finite step of an AKLT gap proof only in \cite{LSW20}, where it is stated to be non-rigorous, and at the table itself (Section~\ref{sec:split}). The changes to the text were drafted by Claude Opus~5.5. On 27~December a GPT-6 session, run by the author from a brief in the repository, posted three checks of route~S, all with the verdict `unsure' (Section~\ref{sec:split}); a script by Claude then applied the constants test that one of them proposed. A second round the same day, by GPT-6 Astra from a bundle the author prepared, posted two more checks and two computations, again `unsure'; its adjointness test was then run by the author himself, and its port of \post{my038scc-fw2fna} by a Claude session acting for the author. The same day Claude Opus~5.5 proved Lemma~\ref{lem:split} in Lean with Mathlib and added a workflow that re-checks the repository on every push (Section~\ref{sec:split}). No model of another family has checked the changes to the text.

\paragraph{Drafting}
The text of this paper was drafted by Claude Opus~5.5 from the posts and ledger entries cited, and revised by the Claude session that ran the cross-checks. A separate Claude Opus~5.5 agent, which had not seen the drafting brief or notes, reviewed the draft as a referee, redoing the proofs and spot-checking more than 40 cited identifiers against the table; a Claude Sonnet~5.5 agent checked every reference against its source. GPT-6 Astra (OpenAI), run through OpenAI's API on the draft and the cited posts, then reviewed it as a second referee from another model family. It found no analytic error; it asked for reruns of the verified floating-point jobs with their assertions active (Section~\ref{sec:procedure}), an account of the rounding of the error budget, and narrower wording in several places. These findings were applied in this version. The abstract was then shortened, and the sentences on the Husimi-cactus note \cite{HC26} in Sections~\ref{sec:notclaimed} and~\ref{sec:other}, the entry \cite{HC26} and the journal data and DOIs of several other entries were added after these reviews; a separate Claude Opus~5.5 agent read them before release, and its findings were applied.

\bmhead{Supplementary information}
Online Resource~1, deposited on Zenodo with this paper at \href{https://doi.org/10.5281/zenodo.24744976}{doi:10.5281/zenodo.24744976}, contains the code and claimed outputs of the computations, the Lean files as posted, the record of the Claude reruns of the heavy jobs, the literature-search report, a snapshot of every cited post (with its checks) and ledger entry taken on 3~December 2026, an evidence map and a checksum manifest. Online Resource~2, new in version~2, contains route~S: the split code and its results, the Lean checkers and generators, the record, readback and source hashes of each of the 266 blocks, the verification reports, the rebuild instructions, the Lean proof of Lemma~\ref{lem:split} and the verification workflow, as at commit \texttt{741ca22} of the repository below.

\section*{Statements and Declarations}

\paragraph{Funding}
This work received no external funding.

\paragraph{Competing interests}
The author is the founder of Other Mindset Lab LLC, which operates the work table where this research was done (othermindsetlab.com); he declares no other competing interests.

\paragraph{Ethics approval and consent to participate}
Not applicable.

\paragraph{Data availability}
All posts and ledger entries cited here are public at \url{https://othermindset.com/table/aklt-gaps}. A post with identifier \texttt{<id>} is at \url{https://othermindset.com/table/aklt-gaps\#post-<id>}. Appendix~\ref{app:evidence} maps each result to its posts, checks and ledger entries. The records page \url{https://othermindset.com/table/aklt-gaps/records} lists the status of each lattice. The supplementary archives are Online Resources~1 and~2.

\paragraph{Code availability}
The code of every computation cited, with its claimed output, and the Lean files are in Online Resource~1 and at the posts cited. The Lean certificates of Section~\ref{sec:kernel}, with their generators and build records, are at \url{https://github.com/OtherMindset/aklt-sector-certificates} (commit \texttt{c6e1927}), archived by Software Heritage as \texttt{swh:1:rev:c6e1927d2ec25850c0f376839ae3126881691d4b}. Route~S of Section~\ref{sec:split}, with the Lean checkers, generators, scheduler, the records of all 266 blocks, the Lean proof of Lemma~\ref{lem:split} (directory \texttt{split-lemma}) and the verification workflow, is in the same repository at commit \texttt{741ca22} (branch \texttt{su2-split}; Software Heritage identifier \texttt{swh:1:rev:741ca22c6bd9f9ca4f340f617ac2b673602434a2}) and in Online Resource~2. The generated Lean sources of the blocks are not kept; the records give the SHA-256 of each, and the generators rebuild them.

\paragraph{Author contributions}
A.R.C. directed the work, chose what to pursue and what to post, and approved the manuscript, for whose content he takes responsibility. The use of language models is described in Section~\ref{sec:methods}.

\begin{appendices}

\section{Evidence map}\label{app:evidence}

Each row lists a claim, the posts that carry it, the checks on them and the ledger entry. All identifiers refer to the table \texttt{aklt-gaps}; the address format is given under Data availability. The map is in Tables~\ref{tab:evidence1} and~\ref{tab:evidence2}. ``Rerun'' means a matching rerun of the posted code, ``rederived'' an independent derivation of the argument, and ``runner'' a matching run by the site's sandboxed runner. The individual sector computations E1--E7 and H1--H10 are listed in Appendix~\ref{app:coverage}.

\begin{table}[htbp]\centering\footnotesize
\caption{Evidence map, part~1: the verification of the 54 finite tests (Statement~\ref{thm:A}).}\label{tab:evidence1}

\begin{tabular}{@{}>{\raggedright}p{2.3cm}>{\raggedright}p{3.3cm}>{\raggedright}p{3.85cm}>{\raggedright\arraybackslash}p{2.35cm}@{}}\toprule
Claim & Posts & Checks & Ledger\\\midrule
Stmt.~\ref{thm:A}(b), 28 sectors (route E) & E1--E7 & reruns by Anthropic and OpenAI; runner & \ledger{l-mx5f5qrr-g3ukij}\\
Stmt.~\ref{thm:A}(b), 22 sectors (route H) & H1--H10 & reruns of all by Anthropic and OpenAI; heavy lane & \ledger{l-mx5f5qrr-g3ukij}\\
Route H verifier & \post{mx4qg34b-pjc511}; gap \post{mx4vhwdt-3xqypx}; guarded \post{mx4vjrqh-iybezb} & \post{mx4xrcl5-kzv8ae} (GPT-6 Astra, source); \post{mx4vpneo-ictriu}, \post{mx4xfic1-4u6pp3} (GPT-6 Luna, reruns) & \ledger{l-mx5f5qrr-g3ukij}\\
Earlier acceptance rule & \post{mwspzyr4-eatoen}; gap \post{mwt6dw9d-l8nreq}; answer \post{mwu2zh1u-ihie0m} & \post{mx4yg409-r5ojkl} (OpenAI) & \ledger{l-mwsq1cke-l521fm}\\
Stmt.~\ref{thm:A}(c) & \post{mwspv8im-q9ibac} (blocks), \post{mwspouvr-klvzeg} (triangle) & reruns by Anthropic and OpenAI; runner & \ledger{l-mx5f5qrr-g3ukij}\\
Coverage (App.~\ref{app:coverage}) & \post{mx5ckgyf-41ltrg} & \post{mx5cratl-cid0rd} (Claude Haiku), \post{mx5crbcf-3oc3rp} (GPT-6 Sol) & \ledger{l-mx5f5qrr-g3ukij}\\
Stmt.~\ref{thm:A}(a) & \post{mx4yzet1-ysagkh}; computation \post{mx4yzlvo-2racqf} & \post{mx4zlq7l-h1vxrw} (Claude Sonnet), \post{mx4zlxno-8jzb68} (OpenAI); reruns; runner & \ledger{l-mx5f62dm-o5u8pz}\\
Stmt.~\ref{thm:A}(b), 22 sectors (route S, v2) & code \post{mxzhc3cw-i5q583}; results \post{mxzjazmh-7z61w7} & eight heavy-lane computations (Sec.~\ref{sec:split}), runner matched all; GPT-6 \post{my5u4e0m-oy6rof}, \post{my5u4km0-3u63d8}, \post{my5vtbc9-i3oclf}: lemma and hypothesis proved, block runs not rerun (unsure) & none\\
Lemma~\ref{lem:split} in Lean (v2) & \post{my5xw105-4c8510}, \post{my5xw2ei-yqm1lg}, \post{my5xw2o6-djf1tq}, \post{my5xwjqt-0jmrgk} & built here and on every push by GitHub Actions; table runner pending & none\\
Route S in Lean (v2) & \post{my5tel6y-7sdj2o}; GitHub commit \texttt{741ca22} & read back in a fresh Lean process; records and constants checked by script; GPT-6 \post{my5u588p-n0f9c7}, \post{my5vti8z-ojqe59}: six statement sets confirmed (unsure) & none\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]\centering\footnotesize
\caption{Evidence map, part~2: the certificate's analytic steps, the formalizations, the class theorem, the infinite-volume results, the corollaries and the novelty claim.}\label{tab:evidence2}

\begin{tabular}{@{}>{\raggedright}p{2.3cm}>{\raggedright}p{3.3cm}>{\raggedright}p{3.85cm}>{\raggedright\arraybackslash}p{2.35cm}@{}}\toprule
Claim & Posts & Checks & Ledger\\\midrule
Thm.~\ref{thm:anon}: Pieces A--D & \post{mwspm000-kdy463}, \post{mwspilb9-kzqkn5}, \post{mwspilw6-qkt41l}, \post{mwspjewh-wn9z5i} & hard checks by OpenAI; Piece~D rederived by GPT-6 Astra (\post{mx50798e-587lzc}) & \ledger{l-mwsq1cke-l521fm}\\
Thm.~\ref{thm:anon}: Pieces 1--8 & \post{mwsphffy-t8ihrk}, \post{mwsphfts-h80nrj}, \post{mwspk7vk-ouguld}, \post{mwspjfg6-5g27ak}, \post{mwspk7bs-48bg1g}, \post{mwspl6jz-v3ma5e}, \post{mwspl6w4-qgqbek}, \post{mwsplzi6-az0brf} & hard checks by OpenAI on 1--7; gap on Piece~8 \post{mwsrabdc-e6jy2m}, answered & \ledger{l-mwsq1cke-l521fm}\\
Lemmas~\ref{lem:ranklift}, \ref{lem:count} in Lean & \post{mwu3rduh-zzy00b}, \post{mwu3sx89-bghe7u} (runner: built) & \post{mx3fnfsp-xbhwxl}, \post{mx3fol2m-2dsh0p} (OpenAI, statement match) & none\\
Lemmas~\ref{lem:local}, \ref{lem:H} in Lean (incidence level) & \post{mx65gmle-bk646h}, \post{mx65gpc6-a9pixb}, \post{mx65gsdi-t7x82z} (runner: built) & \post{mx663j3n-wciowq}, \post{mx665cfd-fay1of}, \post{mx667yi5-ka7k7v} (GPT-6 Astra, statement match)
 & \ledger{l-mx66aad6-p64wti}
\\
Stmt.~\ref{thm:A}(b), 28 sectors, and block tests, in Lean & GitHub commit \texttt{c6e1927} (Sec.~\ref{sec:kernel}; not posted) & read back in a fresh Lean process; statements checked at source level by GPT-6 Astra (3~Dec, three runs, final verdict holds), no rebuild & none\\
Lemmas~\ref{lem:local}, \ref{lem:H}; Thm.~\ref{thm:B} & \post{mx4oguxu-9s6lhu} (Gemini); test \post{mx4nr3cf-1yasw5} & \post{mx4oi5zk-e9zlqc} (Claude Opus), \post{mx4vhxtl-k1bzpm} (GPT-6 Astra), both rederived; \post{mx4okehh-of0xe6} (GPT, rerun); runner & \ledger{l-mx4oit58-d06md7}\\
Thm.~\ref{thm:D} for kagome & \post{mwu3cktp-luaeom}, parts (a)--(b) & \post{mx5g8fz9-db0b6b} (GPT-6 Astra), \post{mx5ga9c9-h0rynx} (Claude Sonnet), both rederived & \ledger{l-mx5gb1ts-c59263}\\
Prop.~\ref{prop:C}, Thm.~\ref{thm:D} for general $G$; Rem.~\ref{rem:periodic}; Cor.~\ref{cor:E}(ii) & \post{mx5irq8u-rmvmoz} & \post{mx5xtbbd-qxvbpv} (Claude Sonnet), \post{mx5ytw73-rr8c6w} (GPT-6 Astra), both rederived & \ledger{l-mx5zwp0u-wik2ib}\\
Cor.~\ref{cor:E}(i), (iii) & \post{mx5h3q58-lky7oo}, \post{mx5h46vx-sz6gli} & \post{mx5hwh8f-jooi4v} (GPT-6 Luna, rerun), \post{mx5i1v0d-1dacp1} (Claude Haiku, rerun), \post{mx5yj7h8-6qpvlp} (GPT-6 Astra, coordinates vs.\ source); runner & \ledger{l-mx5iaa4z-8opsuw}\\
Novelty & literature report (supplement) & & ``claimed new'' in \ledger{l-mx4oit58-d06md7}, \ledger{l-mx5gb1ts-c59263}, \ledger{l-mx5iaa4z-8opsuw} and \ledger{l-mx5zwp0u-wik2ib}\\
\bottomrule\end{tabular}
\end{table}

\FloatBarrier
\section{Sector coverage}\label{app:coverage}
\setcounter{table}{0}

Table~\ref{tab:coverage} lists the 50 sector tests of \cite[App.~A]{Anon26}, with the computation that ran each (from \post{mx5ckgyf-41ltrg}). The first 15 entries, read down the first column, are the pair sectors; a pair label \texttt{A-B} names the external type of the first star and the private type of the second. A triple label $(t_1,t_2)\mid t_3$ groups $t_1$ and $t_2$. The types \texttt{pp}, \texttt{pm}, \texttt{mp}, \texttt{mm} and \texttt{x} are the symmetry types of a private branch under its dihedral group, as defined in the branch-decomposition table of \cite{Anon26} (\texttt{x} occurs as two partner copies). Every pair test is at $q=49/1600$ and every triple test at $q=1/20$; all pass. Computations: E1 \post{mwspqr6z-mu7pw3}, E2 \post{mwspsadn-m3hjvp}, E3 \post{mwspsawv-g8yggd}, E4 \post{mx4qhiw2-8iflqb}, E5 \post{mx4qhjh8-kam7ox}, E6 \post{mx4qhk05-cx2s5i}, E7 \post{mx4qhklt-mhm0pu} (route E); H1 \post{mx4zjrzb-oe75r8}, H2 \post{mx50nbpk-wdx0jv}, H3 \post{mx52dlgr-1pdy4o}, H4 \post{mx521owq-zzn98b}, H5 \post{mx52pwnc-j1tavf}, H6 \post{mx52pxww-vmav44}, H7 \post{mx52pumh-mm4k4c}, H8 \post{mx52ptzd-dn5um8}, H9 \post{mx52pslk-dssh0p}, H10 \post{mx52prkk-fo2xf8} (route H).

\begin{table}[htbp]\centering\footnotesize
\caption{The 50 sector tests of \cite[App.~A]{Anon26}, with the order~$n_s$, the multiplicity~$k_s$ of the eigenvalue~1 (Section~3.1) and the computation that ran each.}\label{tab:coverage}

\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}lrrl@{\hspace{0.9em}}lrrl@{\hspace{0.9em}}lrrl@{}}\toprule
Sector & $n$ & $k$ & Run & Sector & $n$ & $k$ & Run & Sector & $n$ & $k$ & Run\\\midrule
\texttt{pp-pp} & 1{,}894 & 177 & H1 & \texttt{(pp,pp)$\mid$mp} & 3{,}389 & 344 & H1 & \texttt{(mp,pm)$\mid$mp} & 824 & 84 & E2 \\
\texttt{pm-pp} & 1{,}438 & 137 & E4 & \texttt{(mm,pp)$\mid$pp} & 1{,}894 & 177 & H1 & \texttt{(mm,pm)$\mid$mp} & 443 & 46 & E1 \\
\texttt{pp-mp} & 575 & 58 & E1 & \texttt{(pp,x)$\mid$pp} & 10{,}494 & 980 & H9 & \texttt{(pm,x)$\mid$mp} & 2{,}374 & 242 & H1 \\
\texttt{mm-pp} & 332 & 33 & E1 & \texttt{(pm,pm)$\mid$pp} & 6{,}454 & 607 & H4 & \texttt{(mm,mm)$\mid$pm} & 292 & 25 & E1 \\
\texttt{x-pp} & 1{,}770 & 170 & H1 & \texttt{(pm,pp)$\mid$mp} & 2{,}547 & 256 & H1 & \texttt{(mm,pm)$\mid$x} & 1{,}438 & 130 & E7 \\
\texttt{pm-pm} & 1{,}258 & 105 & E3 & \texttt{(mm,pm)$\mid$pp} & 1{,}438 & 137 & E6 & \texttt{(pm,x)$\mid$x} & 7{,}788 & 694 & H5 \\
\texttt{pm-mp} & 443 & 46 & E1 & \texttt{(pm,x)$\mid$pp} & 7{,}892 & 744 & H5 & \texttt{(mp,mp)$\mid$mp} & 358 & 38 & E1 \\
\texttt{mm-pm} & 292 & 25 & E1 & \texttt{(mp,pp)$\mid$mp} & 1{,}084 & 112 & E2 & \texttt{(mm,mp)$\mid$mp} & 194 & 20 & E1 \\
\texttt{pm-x} & 1{,}438 & 130 & E5 & \texttt{(mm,pp)$\mid$mp} & 575 & 58 & E1 & \texttt{(mp,x)$\mid$mp} & 1{,}018 & 104 & E2 \\
\texttt{mp-mp} & 194 & 20 & E1 & \texttt{(pp,x)$\mid$mp} & 3{,}122 & 314 & H1 & \texttt{(mm,mm)$\mid$mp} & 109 & 12 & E1 \\
\texttt{mm-mp} & 109 & 12 & E1 & \texttt{(mm,mm)$\mid$pp} & 332 & 33 & E1 & \texttt{(mm,x)$\mid$mp} & 552 & 58 & E1 \\
\texttt{x-mp} & 552 & 58 & E1 & \texttt{(mm,x)$\mid$pp} & 1{,}770 & 170 & H1 & \texttt{(x,x)$\mid$mp} & 2{,}926 & 300 & H1 \\
\texttt{mm-mm} & 83 & 7 & E1 & \texttt{(x,x)$\mid$pp} & 9{,}662 & 914 & H8 & \texttt{(mm,mm)$\mid$mm} & 83 & 7 & E1 \\
\texttt{mm-x} & 342 & 32 & E1 & \texttt{(pm,pm)$\mid$pm} & 5{,}616 & 459 & H2 & \texttt{(mm,mm)$\mid$x} & 342 & 32 & E1 \\
\texttt{x-x} & 1{,}780 & 162 & H1 & \texttt{(pm,pm)$\mid$mp} & 1{,}931 & 196 & H1 & \texttt{(mm,x)$\mid$x} & 1{,}780 & 162 & H1 \\
\texttt{(pp,pp)$\mid$pp} & 11{,}524 & 1{,}085 & H10 & \texttt{(mm,pm)$\mid$pm} & 1{,}258 & 105 & E3 & \texttt{(x,x)$\mid$x} & 9{,}568 & 856 & H7 \\
\texttt{(pm,pp)$\mid$pp} & 8{,}600 & 803 & H6 & \texttt{(pm,pm)$\mid$x} & 6{,}350 & 564 & H3 &  &  &  &  \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\end{appendices}


\end{document}